\documentclass[11pt]{article}
\newcommand{\shorttitle}{Three forbidden squares per line}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.92]{helvet}

\usepackage[a4paper,textwidth=161mm,top=22mm,bottom=22mm,headheight=14pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{upquote}
\usepackage{booktabs,graphicx,enumitem}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,patterns,angles,quotes,fit,shapes.geometric}
\usepackage{caption,fancyvrb,fvextra}
\usepackage{titlesec,fancyhdr}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{Ink}{HTML}{152C41}
\definecolor{Ocean}{HTML}{155698}
\definecolor{Ember}{HTML}{BC4815}
\definecolor{Pine}{HTML}{00756D}
\definecolor{Rose}{HTML}{AB2941}
\definecolor{Mist}{HTML}{E6EEF4}
\definecolor{Slate}{HTML}{496071}
\hypersetup{colorlinks=true,linkcolor=Ocean,urlcolor=Ocean,citecolor=Pine,pdfauthor={Ivan Litvak}}
\color{Ink}
\fancypagestyle{opening}{\fancyhf{}\fancyfoot[C]{\small\sffamily\thepage}}
\titleformat{\section}{\sffamily\bfseries\Large\color{Ink}}{\textcolor{Pine}{\thesection}}{.65em}{}
\titleformat{\subsection}{\sffamily\bfseries\large\color{Ink}}{\thesubsection}{.55em}{}
\titlespacing*{\section}{0pt}{2.3ex plus .4ex minus .2ex}{.9ex}
\titlespacing*{\subsection}{0pt}{1.8ex plus .35ex minus .3ex}{.6ex}
\newtheoremstyle{result}{8pt}{7pt}{\normalfont}{}{\sffamily\bfseries\color{Ocean}}{.}{.55em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\setlist{leftmargin=1.5em,topsep=3pt,itemsep=2pt,parsep=2pt}
\selectfont
\newcommand{\paperhead}[1]{\thispagestyle{opening}
{\raggedright\sffamily\bfseries\fontsize{22}{25}\selectfont #1\par}
\vspace{3pt}
{\large Ivan Litvak}\quad{\sffamily\small\color{Slate}1 January 2027}
\hfill{\small\sffamily\href{https://orcid.org/0009-0006-1299-4120}{ORCID 0009-0006-1299-4120}}\par
\vspace{2pt}\textcolor{Pine}{\rule{\linewidth}{1.1pt}}\par\vspace{2pt}}
\newcommand{\key}[1]{{\sffamily\bfseries\color{Pine}#1}}
\newcommand{\leanlabel}[1]{\par\smallskip{\sffamily\small\bfseries\color{Ocean}Lean 4\enspace\textbar\enspace #1}\par\nobreak}
\fvset{fontsize=\small,frame=leftline,framerule=1.2pt,rulecolor=\color{Ocean},framesep=5pt,xleftmargin=6pt,tabsize=2,formatcom=\color{Ink}}
\tikzset{every picture/.style={font=\sffamily\small,>=Latex,line cap=round,line join=round},
guide/.style={draw=Slate!45,thin},flow/.style={->,draw=Pine,line width=1.1pt},
tag/.style={font=\sffamily\bfseries\footnotesize,text=Slate}}
\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb{N}}}
\DeclareUnicodeCharacter{211D}{\ensuremath{\mathbb{R}}}
\DeclareUnicodeCharacter{2124}{\ensuremath{\mathbb{Z}}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2265}{\ensuremath{\ge}}
\DeclareUnicodeCharacter{2260}{\ensuremath{\ne}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2203}{\ensuremath{\exists}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{2228}{\ensuremath{\vee}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{00D7}{\ensuremath{\times}}
\DeclareUnicodeCharacter{2022}{\ensuremath{\bullet}}
\DeclareUnicodeCharacter{03B4}{\ensuremath{\delta}}
\DeclareUnicodeCharacter{03BB}{\ensuremath{\lambda}}
\DeclareUnicodeCharacter{03C1}{\ensuremath{\rho}}
\DeclareUnicodeCharacter{2080}{\ensuremath{_0}}
\DeclareUnicodeCharacter{2081}{\ensuremath{_1}}
\DeclareUnicodeCharacter{2082}{\ensuremath{_2}}
\DeclareUnicodeCharacter{2212}{\ensuremath{-}}
\DeclareUnicodeCharacter{2211}{\ensuremath{\sum}}
\DeclareUnicodeCharacter{220F}{\ensuremath{\prod}}
\DeclareUnicodeCharacter{2228}{\ensuremath{\vee}}
\DeclareUnicodeCharacter{222B}{\ensuremath{\int}}
\DeclareUnicodeCharacter{03C3}{\ensuremath{\sigma}}
\DeclareUnicodeCharacter{2205}{\ensuremath{\emptyset}}
\DeclareUnicodeCharacter{2209}{\ensuremath{\notin}}
\DeclareUnicodeCharacter{03B1}{\ensuremath{\alpha}}
\DeclareUnicodeCharacter{03BD}{\ensuremath{\nu}}
\DeclareUnicodeCharacter{0394}{\ensuremath{\Delta}}
\DeclareUnicodeCharacter{226A}{\ensuremath{\ll}}
\DeclareUnicodeCharacter{03B5}{\ensuremath{\varepsilon}}
\DeclareUnicodeCharacter{03B7}{\ensuremath{\eta}}
\usepackage{needspace}
\newenvironment{plate}{\par\smallskip\noindent\begin{minipage}{\linewidth}\centering}{\end{minipage}\par\smallskip}
\AtBeginEnvironment{Verbatim}{\needspace{5\baselineskip}}
\fvset{samepage=true,fontsize=\footnotesize}
\newcommand{\lean}[1]{\textcolor{Ocean}{\texttt{#1}}}
\newcommand{\stephead}[1]{\par\smallskip{\sffamily\bfseries\color{Pine}#1}\enspace}

\newcommand{\symb}[1]{\textcolor{Ocean}{#1}}

\newcommand{\per}{\operatorname{per}}
\newcommand{\E}{\mathbb E}

\newcommand{\K}[1]{K^{\oplus #1}}

\newcommand{\al}[1]{\overline{#1}}
\newcommand{\df}{\mathop{}\!\mathrm d}

\newcommand{\coef}[1]{[z^{#1}]}
\newcommand{\fa}[2]{(#1)_{\underline{#2}}}

\newcommand{\intt}[1]{\int_{#1}^{\infty} e^{-x}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{\nolinkurl{#1}}}}
\newcommand{\src}[2]{\href{#1}{#2}}
\tikzset{
  axis/.style={-{Latex[length=1.7mm]},Slate,thin},
  dot/.style={circle,inner sep=0pt,minimum size=4.5pt,fill=Ocean},
  square/.style={rectangle,inner sep=0pt,minimum size=4.5pt,fill=Ember},
  target/.style={diamond,inner sep=0pt,minimum size=6pt,fill=Pine},
  note/.style={font=\sffamily\footnotesize,align=center,text=Ink},
  micro/.style={font=\sffamily\scriptsize,align=center,text=Slate},
  link/.style={-{Latex[length=2mm]},Ocean,line width=.9pt},
  cross/.style={-{Latex[length=2mm]},Ember,line width=1.1pt}}
\newcommand{\gridK}[1][Ocean]{%
\fill[white] (0,0) rectangle (3,-3);
\fill[#1] (0,0) rectangle ++(1,-1);
\fill[#1] (1,0) rectangle ++(1,-1);
\fill[#1] (2,0) rectangle ++(1,-1);
\fill[#1] (0,-1) rectangle ++(1,-1);
\fill[#1] (1,-1) rectangle ++(1,-1);
\fill[#1] (2,-1) rectangle ++(1,-1);
\fill[#1] (0,-2) rectangle ++(1,-1);
\fill[#1] (1,-2) rectangle ++(1,-1);
\fill[#1] (2,-2) rectangle ++(1,-1);
\draw[step=1,Slate!38!white,line width=.20pt] (0,0) grid (3,-3);
\draw[Slate,line width=.44pt] (0,0) rectangle (3,-3);
}
\newcommand{\gridA}[1][Ocean]{%
\fill[white] (0,0) rectangle (4,-4);
\fill[#1] (0,0) rectangle ++(1,-1);
\fill[#1] (1,0) rectangle ++(1,-1);
\fill[#1] (2,0) rectangle ++(1,-1);
\fill[#1] (0,-1) rectangle ++(1,-1);
\fill[#1] (1,-1) rectangle ++(1,-1);
\fill[#1] (3,-1) rectangle ++(1,-1);
\fill[#1] (0,-2) rectangle ++(1,-1);
\fill[#1] (2,-2) rectangle ++(1,-1);
\fill[#1] (3,-2) rectangle ++(1,-1);
\fill[#1] (1,-3) rectangle ++(1,-1);
\fill[#1] (2,-3) rectangle ++(1,-1);
\fill[#1] (3,-3) rectangle ++(1,-1);
\draw[step=1,Slate!38!white,line width=.20pt] (0,0) grid (4,-4);
\draw[Slate,line width=.44pt] (0,0) rectangle (4,-4);
}
\newcommand{\gridB}[1][Ocean]{%
\fill[white] (0,0) rectangle (5,-5);
\fill[#1] (0,0) rectangle ++(1,-1);
\fill[#1] (1,0) rectangle ++(1,-1);
\fill[#1] (2,0) rectangle ++(1,-1);
\fill[#1] (0,-1) rectangle ++(1,-1);
\fill[#1] (1,-1) rectangle ++(1,-1);
\fill[#1] (2,-1) rectangle ++(1,-1);
\fill[#1] (0,-2) rectangle ++(1,-1);
\fill[#1] (3,-2) rectangle ++(1,-1);
\fill[#1] (4,-2) rectangle ++(1,-1);
\fill[#1] (1,-3) rectangle ++(1,-1);
\fill[#1] (3,-3) rectangle ++(1,-1);
\fill[#1] (4,-3) rectangle ++(1,-1);
\fill[#1] (2,-4) rectangle ++(1,-1);
\fill[#1] (3,-4) rectangle ++(1,-1);
\fill[#1] (4,-4) rectangle ++(1,-1);
\draw[step=1,Slate!38!white,line width=.20pt] (0,0) grid (5,-5);
\draw[Slate,line width=.44pt] (0,0) rectangle (5,-5);
}

\newcommand{\gridNear}[1][Ocean]{%
\fill[white] (0,0) rectangle (3,-3);
\fill[#1] (0,0) rectangle ++(1,-1);
\fill[#1] (1,0) rectangle ++(1,-1);
\fill[#1] (2,0) rectangle ++(1,-1);
\fill[#1] (0,-1) rectangle ++(1,-1);
\fill[#1] (1,-1) rectangle ++(1,-1);
\fill[#1] (2,-1) rectangle ++(1,-1);
\fill[#1] (0,-2) rectangle ++(1,-1);
\fill[#1] (1,-2) rectangle ++(1,-1);
\draw[step=1,Slate!38!white,line width=.20pt] (0,0) grid (3,-3);
\draw[Slate,line width=.44pt] (0,0) rectangle (3,-3);
}
\newcommand{\gridAdjacent}[1][Ocean]{%
\fill[white] (0,0) rectangle (4,-4);
\fill[#1] (2,0) rectangle ++(1,-1);
\fill[#1] (3,0) rectangle ++(1,-1);
\fill[#1] (1,-1) rectangle ++(1,-1);
\fill[#1] (2,-1) rectangle ++(1,-1);
\fill[#1] (3,-1) rectangle ++(1,-1);
\fill[#1] (0,-2) rectangle ++(1,-1);
\fill[#1] (1,-2) rectangle ++(1,-1);
\fill[#1] (3,-2) rectangle ++(1,-1);
\fill[#1] (0,-3) rectangle ++(1,-1);
\fill[#1] (1,-3) rectangle ++(1,-1);
\fill[#1] (2,-3) rectangle ++(1,-1);
\draw[step=1,Slate!38!white,line width=.20pt] (0,0) grid (4,-4);
\draw[Slate,line width=.44pt] (0,0) rectangle (4,-4);
}
\newcommand{\gridSeparate}[1][Ocean]{%
\fill[white] (0,0) rectangle (4,-4);
\fill[#1] (0,0) rectangle ++(1,-1);
\fill[#1] (1,0) rectangle ++(1,-1);
\fill[#1] (0,-1) rectangle ++(1,-1);
\fill[#1] (2,-1) rectangle ++(1,-1);
\fill[#1] (3,-1) rectangle ++(1,-1);
\fill[#1] (1,-2) rectangle ++(1,-1);
\fill[#1] (2,-2) rectangle ++(1,-1);
\fill[#1] (3,-2) rectangle ++(1,-1);
\fill[#1] (1,-3) rectangle ++(1,-1);
\fill[#1] (2,-3) rectangle ++(1,-1);
\fill[#1] (3,-3) rectangle ++(1,-1);
\draw[step=1,Slate!38!white,line width=.20pt] (0,0) grid (4,-4);
\draw[Slate,line width=.44pt] (0,0) rectangle (4,-4);
}
\newcommand{\gridTwin}[1][Ocean]{%
\fill[white] (0,0) rectangle (6,-6);
\fill[#1] (0,0) rectangle ++(1,-1);
\fill[#1] (1,0) rectangle ++(1,-1);
\fill[#1] (2,0) rectangle ++(1,-1);
\fill[#1] (0,-1) rectangle ++(1,-1);
\fill[#1] (1,-1) rectangle ++(1,-1);
\fill[#1] (2,-1) rectangle ++(1,-1);
\fill[#1] (0,-2) rectangle ++(1,-1);
\fill[#1] (3,-2) rectangle ++(1,-1);
\fill[#1] (4,-2) rectangle ++(1,-1);
\fill[#1] (1,-3) rectangle ++(1,-1);
\fill[#1] (3,-3) rectangle ++(1,-1);
\fill[#1] (5,-3) rectangle ++(1,-1);
\fill[#1] (2,-4) rectangle ++(1,-1);
\fill[#1] (4,-4) rectangle ++(1,-1);
\fill[#1] (5,-4) rectangle ++(1,-1);
\fill[#1] (3,-5) rectangle ++(1,-1);
\fill[#1] (4,-5) rectangle ++(1,-1);
\fill[#1] (5,-5) rectangle ++(1,-1);
\draw[step=1,Slate!38!white,line width=.20pt] (0,0) grid (6,-6);
\draw[Slate,line width=.44pt] (0,0) rectangle (6,-6);
}
\newcommand{\gridRepeat}[1][Ocean]{%
\fill[white] (0,0) rectangle (6,-6);
\fill[#1] (0,0) rectangle ++(1,-1);
\fill[#1] (1,0) rectangle ++(1,-1);
\fill[#1] (2,0) rectangle ++(1,-1);
\fill[#1] (3,-1) rectangle ++(1,-1);
\fill[#1] (4,-1) rectangle ++(1,-1);
\fill[#1] (5,-1) rectangle ++(1,-1);
\fill[#1] (0,-2) rectangle ++(1,-1);
\fill[#1] (1,-2) rectangle ++(1,-1);
\fill[#1] (3,-2) rectangle ++(1,-1);
\fill[#1] (2,-3) rectangle ++(1,-1);
\fill[#1] (4,-3) rectangle ++(1,-1);
\fill[#1] (5,-3) rectangle ++(1,-1);
\fill[#1] (0,-4) rectangle ++(1,-1);
\fill[#1] (1,-4) rectangle ++(1,-1);
\fill[#1] (4,-4) rectangle ++(1,-1);
\fill[#1] (2,-5) rectangle ++(1,-1);
\fill[#1] (3,-5) rectangle ++(1,-1);
\fill[#1] (5,-5) rectangle ++(1,-1);
\draw[step=1,Slate!38!white,line width=.20pt] (0,0) grid (6,-6);
\draw[Slate,line width=.44pt] (0,0) rectangle (6,-6);
}
\newcommand{\gridCube}[1][Ocean]{%
\fill[white] (0,0) rectangle (6,-6);
\fill[#1] (0,0) rectangle ++(1,-1);
\fill[#1] (1,0) rectangle ++(1,-1);
\fill[#1] (2,0) rectangle ++(1,-1);
\fill[#1] (3,-1) rectangle ++(1,-1);
\fill[#1] (4,-1) rectangle ++(1,-1);
\fill[#1] (5,-1) rectangle ++(1,-1);
\fill[#1] (0,-2) rectangle ++(1,-1);
\fill[#1] (3,-2) rectangle ++(1,-1);
\fill[#1] (4,-2) rectangle ++(1,-1);
\fill[#1] (1,-3) rectangle ++(1,-1);
\fill[#1] (2,-3) rectangle ++(1,-1);
\fill[#1] (5,-3) rectangle ++(1,-1);
\fill[#1] (1,-4) rectangle ++(1,-1);
\fill[#1] (3,-4) rectangle ++(1,-1);
\fill[#1] (5,-4) rectangle ++(1,-1);
\fill[#1] (0,-5) rectangle ++(1,-1);
\fill[#1] (2,-5) rectangle ++(1,-1);
\fill[#1] (4,-5) rectangle ++(1,-1);
\draw[step=1,Slate!38!white,line width=.20pt] (0,0) grid (6,-6);
\draw[Slate,line width=.44pt] (0,0) rectangle (6,-6);
}
\newcommand{\gridRing}[1][Ocean]{%
\fill[white] (0,0) rectangle (9,-9);
\fill[#1] (0,0) rectangle ++(1,-1);
\fill[#1] (1,0) rectangle ++(1,-1);
\fill[#1] (2,0) rectangle ++(1,-1);
\fill[#1] (0,-1) rectangle ++(1,-1);
\fill[#1] (1,-1) rectangle ++(1,-1);
\fill[#1] (2,-1) rectangle ++(1,-1);
\fill[#1] (0,-2) rectangle ++(1,-1);
\fill[#1] (1,-2) rectangle ++(1,-1);
\fill[Ember] (5,-2) rectangle ++(1,-1);
\fill[#1] (3,-3) rectangle ++(1,-1);
\fill[#1] (4,-3) rectangle ++(1,-1);
\fill[#1] (5,-3) rectangle ++(1,-1);
\fill[#1] (3,-4) rectangle ++(1,-1);
\fill[#1] (4,-4) rectangle ++(1,-1);
\fill[#1] (5,-4) rectangle ++(1,-1);
\fill[#1] (3,-5) rectangle ++(1,-1);
\fill[#1] (4,-5) rectangle ++(1,-1);
\fill[Ember] (8,-5) rectangle ++(1,-1);
\fill[#1] (6,-6) rectangle ++(1,-1);
\fill[#1] (7,-6) rectangle ++(1,-1);
\fill[#1] (8,-6) rectangle ++(1,-1);
\fill[#1] (6,-7) rectangle ++(1,-1);
\fill[#1] (7,-7) rectangle ++(1,-1);
\fill[#1] (8,-7) rectangle ++(1,-1);
\fill[Ember] (2,-8) rectangle ++(1,-1);
\fill[#1] (6,-8) rectangle ++(1,-1);
\fill[#1] (7,-8) rectangle ++(1,-1);
\draw[step=1,Slate!38!white,line width=.20pt] (0,0) grid (9,-9);
\draw[Slate,line width=.44pt] (0,0) rectangle (9,-9);
}

\hypersetup{pdftitle={Which boards with three forbidden squares per line have the two largest permanents?},
pdfsubject={An exact ranking of matchings of every size from four to the order of the board},
pdfkeywords={permanent, matchings, rook polynomial, Latin rectangles, regular bipartite graphs}}
\begin{document}
\paperhead{Which boards with three forbidden squares per line have the two largest permanents?}

\key{Abstract.}
On an $n\times n$ board, forbid exactly three squares in each row and each column.
How should the forbidden squares be arranged to leave the most ways to place
$k$ nonattacking rooks? For every $n\ge10$, the same two boards rank first and
second for every $4\le k\le n$. Each is unique up to independent permutations
of rows and columns. Their forbidden patterns consist of full $3\times3$
blocks and at most one further block of order at most seven. Taking $k=n$
gives the two largest distinct permanents for line sum $n-3$ and confirms
the threshold suggested by Wanless. For $3\mid n$, four types tie for third
place at $k=4,5$. The proof uses a count of four-cycles
twice. It controls a signed integral near full occupancy and the coefficients
of a translated polynomial for smaller placements. Lean~4 with Mathlib verifies
the classification, its corollaries and a uniform expansion of the gap.

{\small\color{Slate}Ivan Litvak initiated the project and provided the research resources.
OpenAI Codex developed the arguments and code. Codex (GPT-6.3 Astra,
Persistent and Light) checked the sources, extended the proofs, wrote the paper
and prepared the figures and Lean project. Three Light agents worked on the
formalization. Article-level time and token totals are unavailable.
This version awaits human mathematical review.\par}

\section{Why counting complete placements is not enough}\label{sec:start}
A complete placement uses every row and column once. It contributes one to
the permanent of the $0$--$1$ matrix with a one on every allowed square.
Consider the following two boards of order nine. The first has three full
forbidden blocks. The second has blocks of orders four and five.

\begin{plate}
\begin{tikzpicture}[x=1cm,y=1cm]
 \node[tag] at (1.3,0) {FORBIDDEN};
 \node[tag] at (4.22,0) {9 ROOKS};
 \node[tag] at (8.13,0) {6 ROOKS};
 \node[tag] at (13.26,0) {12 ROOKS};
 \foreach \v/\lab in {-.41/I,-2.52/II}{
  \node[font=\sffamily\bfseries] at (.08,\v-.88) {\lab};
  \begin{scope}[shift={(.46,\v)},x=.193cm,y=.193cm]
   \draw[step=1,Slate!20,very thin] (0,0) grid (9,-9);
   \ifdim\v pt>-1pt
    \gridK
    \begin{scope}[shift={(3,-3)}]\gridK\end{scope}
    \begin{scope}[shift={(6,-6)}]\gridK\end{scope}
   \else
    \gridA[Pine]\begin{scope}[shift={(4,-4)}]\gridB[Pine]\end{scope}
   \fi
   \draw[Slate,thin] (0,0) rectangle (9,-9);
  \end{scope}
 }
 \foreach \y/\a/\b/\c/\co in {-1.28/{12\,096}/{497\,988}/{17\,927\,568}/Ocean,
 -3.39/{12\,108}/{497\,087}/{17\,895\,132}/Pine}{
 \node[text=\co,font=\large] at (4.22,\y) {$\a$};
 \node[text=\co,font=\large] at (8.13,\y) {$\b$};
 \draw[->,thick,draw=\co] (9.37,\y)--node[above,Ink]{$\times 36$}(11.48,\y);
 \node[text=\co,font=\large] at (13.26,\y) {$\c$};
 }
 \draw[Pine,line width=1.1pt] (3.48,-3.69)--(4.96,-3.69);
 \draw[Ocean,line width=1.1pt] (7.21,-1.57)--(9.05,-1.57);
 \draw[Ocean,line width=1.1pt] (12.01,-1.57)--(14.51,-1.57);
 \draw[guide,dashed] (5.99,.21)--(5.99,-4.3);
 \node[micro] at (4.22,-4.31) {old board};
 \node[micro] at (8.13,-4.31) {old board};
 \node[micro] at (13.26,-4.31) {after adjoining a block};
\end{tikzpicture}
\captionof{figure}{Filled squares are forbidden. Board II wins by 12 with nine rooks
\cite[\S4]{MW}. Adjoin a full forbidden block of order three to each board. Now
board I wins by $36\cdot901=32\,436$. Underlines mark the larger entries.}
\label{fig:switch}
\end{plate}

The three new rows must send their rooks to old columns. The three new
columns must receive rooks from old rows. Exactly six old rooks remain.
Conversely, each placement of six old rooks extends in $3!\,3!=36$ ways.
The order reversal is forced by a different count on the original boards.

We will keep track of \emph{every} placement size. At order ten a stronger
phenomenon begins. The top two patterns agree across all sizes for which
the choice of board matters.

\clearpage
\subsection{The two patterns for each order}\label{sec:patterns}
Write $F$ for the matrix of \emph{forbidden} squares and $\al F=J_n-F$ for
the allowed board, where $J_n$ is the all-ones matrix. A \emph{type} is an
orbit under independent permutations of rows and columns. The sum
$F\oplus G$ puts the forbidden patterns on the diagonal. Both off-diagonal
rectangles are entirely allowed. Write $r_k(V)$ for the number of ways of
putting $k$ nonattacking rooks on the ones of $V$.

\begin{plate}
\begin{tikzpicture}[x=.295cm,y=.295cm]
 \foreach \name/\u/\size in {K/0/3,A/6.6/4,B/14.2/5,C/22.8/5,S/31.4/6,T/41/7}{
  \begin{scope}[shift={(\u,0)}]
   \csname grid\name\endcsname
   \node[font=\large] at (\size/2,1.33) {$\name$};
   \node[micro] at (\size/2,-8.35) {order \size};
  \end{scope}}
\end{tikzpicture}
\captionof{figure}{The six building blocks of $F$. Every shaded square is
forbidden. The blue parts of $S$ and $T$ are full three-by-three
blocks missing one square each. Orange squares connect the two parts.}
\label{fig:blocks}
\end{plate}

Here $K=J_3$ and $A=J_4-I_4$. The allowed complements of $B$ and $C$
within their five-by-five boards are, respectively, $C_4\sqcup C_6$ and
$C_{10}$. In this graph description the rows and columns are the two vertex
classes, a one is an edge and $C_\ell$ is a cycle of length $\ell$.
The drawings specify $S$ and $T$ completely.

\begin{theorem}[Simultaneous first and second places]\label{thm:main}
Let $n\ge10$ and $4\le k\le n$. Among all $F$ with three ones in each row
and column, the two largest \emph{distinct} values of $r_k(\al F)$ occur
at the types below, each at a unique type. Append copies of $K$ to the
listed core to reach order $n$. The symbol $\varnothing$ denotes order zero.
\begin{center}
\begin{tabular}{ccccc}
\toprule
$n\bmod 3$ & First core & Second core & First example & $\per$ values, first and second\\
\midrule
$0$ & $\varnothing$ & $S$ & $n=12$ & $17\,927\,568\quad 17\,909\,712$\\
$1$ & $A$ & $T$ & $n=10$ & $127\,044\qquad126\,864$\\
$2$ & $B$ & $C$ & $n=11$ & $1\,448\,640\quad 1\,448\,352$\\
\bottomrule
\end{tabular}
\end{center}
For $0\le k\le3$ all the boards have equal counts.
\end{theorem}

For instance, at $n=10$ compare $A\oplus K\oplus K$ with $T\oplus K$.
The gap is 180 for ten rooks. It is five for four rooks.

In particular, $r_n(\al F)=\per(\al F)$ gives the answer for binary
matrices with every line sum equal to $n-3$. Formula~\eqref{eq:values}
below evaluates both ranks without an extremal search. The threshold is
sharp for the displayed classification by Figure~\ref{fig:switch}.

\leanlabel{The same pair works for every placement size}
\begin{Verbatim}
theorem all_placements (n : ℕ) (hn : 10 ≤ n) :
    ∃ W S : Mat n, ∀ k, 4 ≤ k → k ≤ n →
      TwoBest Cubic Iso (fun A => count A k) W S := by
\end{Verbatim}
A board in \lean{Mat n} lists the forbidden columns of each row.
The choice of $W,S$ precedes the choice of $k$. The predicate
\lean{TwoBest} includes the strict gap and characterizes equality
at each rank by the corresponding type. The companion theorem
\lean{placements} specifies $W,S$ by the table.

\clearpage
\subsection{What was known and where the comparison changes}

Minc's Problem~4 asks for the largest permanent at prescribed line sum $d$
when $d$ does not divide $n$ \cite{Minc,CW,Lavi}. We treat the line
$d=n-3$. Here $d\nmid n$ for $n\ge7$, since a divisor would also divide
three. Throughout, the degree of the \emph{forbidden} graph is three.

\stephead{The maximum.}
McKay and Wanless \cite[Table~1 and Theorem~10]{MW} gave the maximizing
patterns for $10\le n\le15$ and settled $3\mid n$ for $n\ge15$.
Their table also shows the value $846\,230\,552\,208$ at $n=16$ with an
asterisk indicating a partial search. Wanless \cite[\S4, (17)]{Wanless}
identified the eventual maximizing types for the other two residues and
suggested the threshold ten. His argument already uses four-cycles to find
the first type. Sheng's preprint \cite{Sheng} treats the divisible case of
the Latin rectangle problem. We use the two moment differences appearing
in its Lemma~1 and derive them here.

Lavi's catalogue \cite{Lavi} reports the maximum for $n\ge69$ and for
$n\ge10$ when every forbidden component has order at most 13. It also
reports the bound for $n\ge42$ for connected patterns avoiding a
three-by-three submatrix with eight ones. It singles out $16\le n\le68$
for further work. Part of this interval is already
covered by the divisible case above. Our proof uses neither the reported
bounds nor previously tabulated maxima as hypotheses.

\stephead{The size of a matching.}
The upper matching conjecture concerns regular graphs on $N$ vertices with
$2d\mid N$. See Davies, Jenssen and Perkins \cite[Theorem~3]{DJP} and
the uniform large-order result of Mani and Mittal
\cite[Theorem~1.1]{MM}. For our allowed graphs, $N=2n$ and $2d\nmid N$.
Here we determine both ranks, with equality cases, for each matching size
from four through $n$.

\subsection{How the proof works}
Delete every connected component equal to $K$ from the forbidden graph.
The remaining \emph{core} has order $m$, measured on one side. Write
$j=n-k$ for the number of unused rows, equally the number of unused columns.

\begin{plate}
\begin{tikzpicture}[x=1cm,y=1cm]
 \node[note,anchor=west] at (0,0) {Remove all $K$\\components};
 \draw[link] (2.58,.12)--(3.27,.9)--(4.24,.9);
 \draw[link] (2.58,-.12)--(3.27,-.9)--(4.24,-.9);
 \node[note,anchor=west] at (4.25,.9) {\symb{$m<12$}\\count the cores};
 \node[note,anchor=west] at (4.25,-.9) {\symb{$m\ge12$}\\count four-cycles};
 \draw[flow] (7.24,.9)--(9.21,.9);
 \node[note,anchor=west] at (9.24,.9) {All sizes at $10,11,12$\\then attach full blocks};
 \draw[flow] (7.24,-.9)--(8.1,-.9)--(8.68,-.35)--(9.21,-.35);
 \draw[flow] (8.1,-.9)--(8.68,-1.45)--(9.21,-1.45);
 \node[note,anchor=west] at (9.24,-.35) {$0\le j\le3$\quad weighted integrals};
 \node[note,anchor=west] at (9.24,-1.45) {$j\ge4$\qquad shifted powers};
\end{tikzpicture}
\captionof{figure}{Two different sizes drive the argument. The order $m$
determines how to compare candidates. In the large-core case the number
$j$ determines which part of the same polynomial identity has a useful sign.}
\label{fig:strategy}
\end{plate}

Why should four-cycles be useful? Three marked forbidden rooks cannot
distinguish cubic boards. With four marks the first variable count is a
rectangle of forbidden squares. The main problem is to keep the sign
of that first difference when all later terms of inclusion--exclusion
enter. Squaring the polynomial of a complete block produces an identity
whose remainder on a real ray is nonnegative. The same remainder has
a controlled size after translating the roots by three. These two
properties explain the two comparisons in the lower branch of the figure.

The proof for permanents alone goes directly from the integral comparison
in Section~\ref{sec:integral} to the conclusion. Section~\ref{sec:high}
handles the remaining placement sizes.

\clearpage
\section{One polynomial records all placement sizes}\label{sec:rook}

Put a minus sign on every marked forbidden rook. If $i$ such rooks are
nonattacking, there are $n-i$ rows and as many columns still free. Record
that number as a power of $x$. The signed rook polynomial is
\begin{equation}\label{eq:rook}
 R_F(x)=\sum_{i=0}^n(-1)^i r_i(F)x^{n-i},
 \qquad R_{F\oplus G}=R_FR_G .
\end{equation}
The product follows by choosing the marked rooks separately in the two
blocks. This is the usual rook form of inclusion--exclusion
\cite{KR,MW}. In particular $R_\varnothing=1$ and
\[
 L(x):=R_K(x)=x^3-9x^2+18x-6 .
\]

\begin{lemma}[Reading the allowed counts]\label{lem:read}
Define a linear functional by
\[
 T_j(x^i)=
 \begin{cases}\binom ij^2(i-j)!,&i\ge j,\\0,&i<j.\end{cases}
 \qquad f_j=j!\,T_j,\qquad f_j(x^i)=i!\binom ij .
\]
Then $T_j(R_F)=r_{n-j}(\al F)$ for $0\le j\le n$. In particular
\begin{equation}\label{eq:factorial}
 \per(\al F)=T_0(R_F)=\intt{0} R_F(x)\df x .
\end{equation}
\end{lemma}
\begin{proof}
After fixing the marked rooks, let $i$ rows and $i$ columns remain. Choose
$j$ of each to leave empty and match the other $i-j$ in any order.
This gives the factor in $T_j$. In the resulting sum a placement using
$h$ forbidden squares has weight $\sum_{a=0}^h(-1)^a\binom ha$.
Exactly the legal placements survive. Finally,
$\intt{0} x^i\df x=i!$ by integration by parts.
\end{proof}

\stephead{An exact formula for both ranks.}
Take either core $V$ in Theorem~\ref{thm:main}, of order $v$. Its value is
\begin{equation}\label{eq:values}
 \boxed{\quad T_{n-k}\left(R_V(x)\,L(x)^{(n-v)/3}\right).\quad}
\end{equation}
For convenience, the following coefficients run from the \emph{constant}
term to the leading term. They follow by the row recursion in
Section~\ref{sec:finite} or directly from Figure~\ref{fig:blocks}.

\begin{center}
\begin{tabular}{cl}
\toprule
$V$ & Coefficients of $R_V$ in increasing degree\\
\midrule
$A$ & $9,\,-44,\,42,\,-12,\,1$\\
$B$ & $-12,\,96,\,-145,\,75,\,-15,\,1$\\
$C$ & $-13,\,95,\,-145,\,75,\,-15,\,1$\\
$S$ & $20,\,-200,\,424,\,-336,\,117,\,-18,\,1$\\
$T$ & $-32,\,384,\,-1100,\,1228,\,-644,\,168,\,-21,\,1$\\
\bottomrule
\end{tabular}
\end{center}

For example, $R_B-R_C=x+1$. At $n=11$ the permanent gap is
$T_0((x+1)L^2)=288$. The value of a block alone would give no such
multiplication rule for the allowed permanent.

\clearpage
\subsection{The strict inequality that survives a new block}

Let $a_j=T_j(R_F-R_G)$ for two forbidden boards of equal order $n$.
Write $a'_i$ for the same difference after adjoining $K$ to each.

\begin{plate}
\begin{tikzpicture}[x=.346cm,y=.346cm]
 \fill[Ember!8] (0,-9) rectangle (9,-12);
 \fill[Ember!8] (9,0) rectangle (12,-9);
 \draw[step=1,Slate!32,very thin] (0,0) grid (12,-12);
 \foreach \p in {0,3,6,9}{\begin{scope}[shift={(\p,-\p)}]\gridK\end{scope}}
 \foreach \i/\k in {1/4,2/5,4/7,5/8,7/1,8/2}
   \fill[Pine] (\k-.5,.5-\i) circle[radius=.3];
 \foreach \i/\k in {3/10,6/11,9/12,10/3,11/6,12/9}
   \fill[Ember] (\k-.5,.5-\i) ++(0,.39) -- ++(.39,-.39)-- ++(-.39,-.39)-- ++(-.39,.39)-- cycle;
 \draw[Slate,thick] (0,0) rectangle (12,-12);
 \draw[Slate] (9,0)--(9,-12) (0,-9)--(12,-9);
 \draw[cross] (15,-3.1)--(13,-3.1)--(10.1,-2.5);
 \node[note,anchor=west] at (15,-3.1) {Old rows to new columns\\choose $p$ new columns};
 \draw[cross] (15,-9.7)--(12.9,-9.7)--(12.9,-13)--(5.5,-13)--(5.5,-11.1);
 \node[note,anchor=west] at (15,-9.7) {New rows to old columns\\choose $q$ new rows};
 \draw[Pine,thick] (4.5,.22)--(4.5,1.42)--(14.7,1.42);
 \node[note,anchor=west] at (15,1.42) {Six old rooks (circles) leave $j=3$ lines free on each side};
 \node[note,anchor=west] at (15,-6.42) {$i=j+3-p-q$ empty rows in the enlarged board};
\end{tikzpicture}
\captionof{figure}{The six circles leave rows and columns $3,6,9$ unused.
The diamonds in the two strips can be chosen independently. A complete
placement requires all three diamonds in each strip.}
\label{fig:attach}
\end{plate}

Use the falling factorial $\fa jp=j(j-1)\cdots(j-p+1)$, including
$\fa j0=1$. From any old placement one may match $p$ old rows to new
columns and $q$ old columns to new rows. There are no allowed squares
in the new corner, so this construction is exhaustive and reversible. Thus
\begin{equation}\label{eq:attach}
 a'_i=\sum_{\substack{j+3-p-q=i\\0\le p,q\le\min(3,j)}}
 \binom3p\fa jp\,\binom3q\fa jq\,a_j .
\end{equation}
In particular $a'_0=36a_3$. A strict inequality at $j=0$ alone is
insufficient, as the opening example demonstrated.

\begin{lemma}[Propagation]\label{lem:extend}
If $n\ge7$, all $a_j\ge0$ and $a_j>0$ for $0\le j\le n-4$, then all
$a'_i\ge0$ and $a'_i>0$ for $0\le i\le n-1$.
\end{lemma}
\begin{proof}
All the coefficients in \eqref{eq:attach} are nonnegative. For
$3\le i\le n-1$ take $j=i-3$ and $p=q=0$. For $i=0,1,2$ take
$j=3$, $p=3$ and $q=3-i$. In each case the displayed choice gives a
strictly positive term.
\end{proof}

\leanlabel{Repeated attachment, with the scaling $f_j=j!\,T_j$}
\begin{Verbatim}
theorem extend_prefix (P : ℤ[X]) (h : ℕ) (hh : 3 ≤ h)
    (hp : Prefix P h) (q : ℕ) : Prefix (P*L^q) (h+3*q) := by
\end{Verbatim}
\lean{Prefix P h} requires nonnegativity at every index and strict positivity
through $h$. The proof works for all integer polynomials. It expands
multiplication by $L$ via the three-term rule
\[
 f_j(xP)=(j+1)f_{j+1}(P)+(2j+1)f_j(P)+j f_{j-1}(P),
\]
where the last term vanishes at $j=0$. This follows by checking monomials
in Lemma~\ref{lem:read}. For example, the scaled version of the complete
placement identity is $f_0(PL)=6f_3(P)$.

\clearpage
\section{Which local feature distinguishes the boards?}\label{sec:cycles}

Two rows and two columns span a four-cycle in $F$ when all four of their
intersections are forbidden. If $t_{ab}$ is the number of common columns
of rows $a,b$, the number of four-cycles and its deficit are
\[
 c(F)=\sum_{a<b}\binom{t_{ab}}2,\qquad D(F)=3n-c(F).
\]
Both quantities add across forbidden components. Each component has
equally many rows and columns by counting its edges from the two sides.
The block $K$ has nine four-cycles, so deleting it leaves $D$ unchanged.
We now work on the core alone.

\begin{lemma}[Loss on the core]\label{lem:loss}
If the core has order $m$, then $c(\text{core})\le5m/3$ and
$D(F)\ge4m/3$.
\end{lemma}
\begin{proof}
Let $u,v,w$ count unordered pairs of distinct rows with overlap $3,2,1$,
respectively. An overlap of three means that the rows are identical.
Call such a pair \emph{twins}. Three identical rows would be a component
$K$, already removed. Counting row pairs in each column gives
\begin{equation}\label{eq:overlap}
 3m=3u+2v+w,\qquad c=3u+v,\qquad 2c=3m+3u-w .
\end{equation}
We need to bound the gain $3u$ and the compulsory loss $w$ together.

\begin{plate}
\begin{tikzpicture}[x=.495cm,y=.495cm]
 \foreach \s/\lab in {0/{One column left over},15.5/{Three different third rows}}{
  \begin{scope}[shift={(\s,0)}]
  \node[tag,anchor=west] at (-.35,1) {\lab};
  \fill[Ocean] (0,0) rectangle (3,-2);
  \ifdim\s pt=0pt
    \fill[Pine] (0,-2) rectangle (2,-3);
    \fill[Ember] (2,-3) rectangle (3,-4);
    \draw[white,thick] (2.21,-3.5)--(2.79,-3.5);
    \node[note,anchor=west] at (4,-3) {split $2+1$\\two pairs of overlap 1};
  \else
    \foreach \k in {0,1,2}{
      \fill[Ember] (\k,-\k-2) rectangle ++(1,-1);
      \draw[white,thick] (\k+.21,-\k-2.5)--(\k+.79,-\k-2.5);}
    \node[note,anchor=west] at (4,-3) {split $1+1+1$\\six pairs of overlap 1};
  \fi
  \draw[step=1,Slate!50,thin] (0,0) grid (3,-5);
  \draw[Slate,thin] (0,0) rectangle (3,-5);
  \draw[Ocean,thick] (3.2,0)--(3.47,0)--(3.47,-2)--(3.2,-2);
  \node[note,anchor=west] at (4,-.92) {twin rows};
  \end{scope}}
\end{tikzpicture}
\captionof{figure}{Only the three columns of the twins are shown.
Each needs a third row. A marked square is the only overlap of its
row with each twin. Filling all three columns from a single third row
would recreate the deleted component.}
\label{fig:twins}
\end{plate}

The supports of different twin pairs are disjoint, since a common
column would need at least four ones. Thus $3u\le m$. In the three
columns of a twin pair the remaining ones split as in
Figure~\ref{fig:twins}. A row supplying any of them has no twin of its
own, since that column is full. Each pair therefore contributes at least
two distinct overlaps of size one, without double counting. Hence
$w\ge2u$. Now $2c\le3m+u\le10m/3$ by \eqref{eq:overlap}.
\end{proof}

For the three possible orders of a large core this gives
\begin{equation}\label{eq:largeD}
\begin{array}{c|ccc}
 n\bmod3&0&1&2\\\hline
 \text{least possible }m\ge12&12&13&14\\
 \text{lower bound on }D&16&18&19\\
 D\text{ of the second type}&8&11&10
\end{array}
\end{equation}
In particular $D\ge16$ and its excess over the second deficit is at
least seven. We will need both bounds.

\clearpage
\subsection{Finding the candidates without a permanent search}

\begin{proposition}\label{prop:four}
For every $n\ge5$ the two types of Theorem~\ref{thm:main} uniquely give
the largest and second largest distinct four-cycle counts in $F$.
\end{proposition}
\begin{proof}
It suffices to minimize the additive deficit $D$. A nonempty core has
order at least four. At order four only $A$ is possible. At order five
the complement has degree two and therefore consists of one ten-cycle
or a four-cycle and a six-cycle. Direct counting gives
\[
\begin{array}{c|rrrrrr}
 \text{core}&\varnothing&A&B&C&S&T\\\hline
 c&0&6&6&5&10&10\\
 D&0&6&9&10&8&11
\end{array}
\]
By Lemma~\ref{lem:loss}, orders $m\ge8$ cannot reach the second place
in their own residue class. The first orders to check in these classes
are $8,9,10$, where the lower bounds on $D$ are $11,12,14$.

Call a three-by-three submatrix with eight ones a \emph{near block}.
If there is none, every twin pair forces six single overlaps, so
$2c\le3m-3u$. At order six this gives $c\le9$. At order seven it gives
the same conclusion unless $u=0$. In that case $w$ is odd by
\eqref{eq:overlap}. The graph joining pairs of rows of overlap one has
even degrees, since the overlaps of each row sum to six and every other
positive overlap is two. Thus $w\ne1$, so $w\ge3$ and $c\le9$ again.

Suppose a near block occurs. It contains five cycles and has just one
edge leaving on each side. A four-cycle crossing the cut would have
to use both leaving edges and the missing edge of the block. Hence
every cycle of length four lies on one side of the cut.

\begin{plate}
\begin{tikzpicture}[x=.43cm,y=.43cm]
 \begin{scope}\gridNear
  \node[note,anchor=west] at (4,-1.5) {order 6\\$5+5=10$};
 \end{scope}
 \begin{scope}[shift={(11.5,0)}]\gridAdjacent
  \node[note,anchor=west] at (4.8,-1.8) {order 7\\$5+4=9$};
 \end{scope}
 \begin{scope}[shift={(24,0)}]\gridSeparate
  \node[note,anchor=west] at (4.8,-1.8) {order 7\\$5+5=10$};
 \end{scope}
 \foreach \u/\v in {2.5/-2.5,12/-.5,24.5/-.5}{
  \draw[white,line width=2.4pt] (\u,\v) circle[radius=.34];
  \draw[Ember,line width=1.35pt] (\u,\v) circle[radius=.34];}
\end{tikzpicture}
\captionof{figure}{What can remain after a near block is removed?
The rings mark the intersections of the deficient rows and
columns. The two four-by-four remainders differ at the ring, a blank
in the middle panel and a forbidden square on the right.}
\label{fig:near}
\end{plate}

At order six the remainder is another near block. Reconnecting the two
deficient pairs of vertices gives $S$. At order seven the four remaining
rows and columns each have degree list $(2,3,3,3)$. In the complement
the two degree-two vertices are adjacent or nonadjacent. In the first
case they form a path on four vertices together with their other
neighbours, leaving two independent edges. In the second case there are
two disjoint two-edge stars and one edge. This exhausts the possibilities
up to row and column permutations. Counting by row overlaps as in
Figure~\ref{fig:near}, only the second case reaches ten cycles. The two
connecting edges are forced, giving $T$.
\end{proof}

\leanlabel{Deficit inequality on actual row supports}
\begin{Verbatim}
theorem defect_bound (c : ℕ) (he : 2*c = cyclesTwice R) :
    4*m ≤ 3*(3*m-c) := by
\end{Verbatim}
The section variables in \lean{Defect.lean} require $m$ row supports of
size three in $m$ columns, three incidences per column and at most two
copies of any one row. The sum \lean{cyclesTwice R} runs over ordered
pairs of distinct rows. The proof counts the overlaps directly. The
proof of \lean{cycles} uses the finite certificates at orders four through
seven in place of the near-block argument.

\clearpage
\section{Small cores and a finite certificate}\label{sec:finite}

Two issues arise in a finite comparison. Two labelled boards can
represent the same type, and a gap at one order can disappear at the
next. We check the total number of labelled boards to address the first
issue. Lemma~\ref{lem:extend} handles the second. The Lean proof of
Lemma~\ref{lem:small} checks prefixes up to order ten
(Section~\ref{sec:prefix}) and uses interpolation at order eleven
(Section~\ref{sec:six}). No orbit counts enter that proof.

\begin{lemma}[Small cores]\label{lem:small}
Theorem~\ref{thm:main} holds within the class of boards whose core has
order $m<12$.
\end{lemma}

\begin{proof}
For $4\le m\le11$ let $n_0$ be the unique member of $\{10,11,12\}$
congruent to $m$ modulo three. Pad every core of order $m$ to $n_0$
by adjoining copies of $K$. At $n_0=12$ include also $\K4$ from the
empty core.

\stephead{Certifying the list.}
The file \lean{boards.tsv} gives a candidate list of cores. A line contains
one integer per row, with the high bit denoting the first column. We
check both degree conditions and exclude three identical rows.
For a core $V$ let $\operatorname{aut}(V)$ count the pairs of row and
column permutations preserving it. Its orbit has size
$(m!)^2/\operatorname{aut}(V)$.

We can count the labelled boards independently. Let $N(a,b,c)$ be the
number of completions when $a,b,c$ labelled columns still need one, two,
three entries, respectively. Each new row has three ones. The terminal
value is $N(0,0,0)=1$. Elsewhere the recurrence is
\begin{equation}\label{eq:label}
 N(a,b,c)=
 \sum_{x+y+z=3}\binom ax\binom by\binom cz\,
 N(a-x+y,b-y+z,c-z),
\end{equation}
with the indices within the respective capacities. Different complete
components use disjoint sets of rows and columns. Mark $i$ of them,
choosing ordered lists of disjoint row triples and column triples,
matching them by position and dividing once by $i!$ to forget the order.
Inclusion--exclusion gives the exact number of labelled cores
\begin{equation}\label{eq:mass}
 \sum_{i=0}^{\lfloor m/3\rfloor}\frac{(-1)^i}{i!}
 \left(\frac{m!}{6^i(m-3i)!}\right)^2 N(0,0,m-3i).
\end{equation}

\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$m$ & $n_0$ & Types & Sum of orbit sizes & Named & Least gap at $j=0$\\
\midrule
4 &10& 1 & 24 & 1 & ---\\
5 &11& 2 & 2\,040 & 2 & ---\\
6 &12& 6 & 297\,000 & 1 & 8\,640\\
7 &10& 15 & 68\,909\,400 & 1 & 36\\
8 &11& 49 & 24\,039\,792\,000 & 0 & 576\\
9 &12& 217 & 12\,023\,684\,789\,760 & 0 & 8\,928\\
10&10& 1\,149 & 8\,301\,823\,992\,403\,200 & 0 & 72\\
11&11& 7\,403 & 7\,673\,034\,207\,041\,280\,000 & 0 & 1\,792\\
\bottomrule
\end{tabular}
\end{center}
The sum agrees with \eqref{eq:mass} in every row. The column headed
\emph{Named} counts the cores of the proposed top two types. The last
column compares the second type to the best unnamed core of order $m$.

\clearpage

\stephead{Certifying distinctness.}
For each possible row bijection between two matrices, partition columns
by the bits seen so far. Paired classes must have equal sizes. When the
next row is matched, split each class according to its new bit. If any
sizes disagree, discard the row map. At a full row bijection, paired
classes of size $h$ contribute $h!$ choices independently. This computes
the exact number of isomorphisms, including automorphisms.

\begin{plate}
\begin{tikzpicture}[x=.48cm,y=.48cm]
 \foreach \s/\d in {0/1,12/2,24/3}{
  \begin{scope}[shift={(\s,0)}]
   \draw[guide] (0,0) rectangle (5,-3);
   \fill[Ocean] (0,0) rectangle (3,-1);
   \ifnum\d>1 \fill[Ocean] (0,-1) rectangle (2,-2);
                \fill[Ocean] (3,-1) rectangle (4,-2);\fi
   \ifnum\d>2 \fill[Ocean] (0,-2) rectangle (1,-3);
                \fill[Ocean] (2,-2) rectangle (3,-3);
                \fill[Ocean] (4,-2) rectangle (5,-3);\fi
   \draw[step=1,Slate!40,very thin] (0,0) grid (5,-3);
   \ifnum\d<3 \fill[Mist] (0,-\d) rectangle (5,-3);\fi
   \draw[Ember,very thick] (3,.36)--(3,-3.32);
   \ifnum\d>1 \draw[Ember,very thick] (2,.36)--(2,-3.32) (4,.36)--(4,-3.32);\fi
   \ifnum\d>2 \draw[Ember,very thick] (1,.36)--(1,-3.32);\fi
  \end{scope}}
 \draw[flow] (6,-1.4)--node[above,note]{row 2}(11,-1.4);
 \draw[flow] (18,-1.4)--node[above,note]{row 3}(23,-1.4);
 \node[note] at (2.5,-4.1) {$3+2$};
 \node[note] at (14.5,-4.1) {$2+1+1+1$};
 \node[note] at (26.5,-4.1) {$1+1+1+1+1$};
\end{tikzpicture}
\captionof{figure}{The first three rows of $C$. Each orange divider
separates different column histories. Once two columns split, no
later choice can make their histories agree again.}
\end{plate}

Two safe shortcuts reduce the number of tests. A row can map only to a
row with the same multiset of overlaps, refined by the overlap multisets
of the other rows. And isomorphic boards have identical rook polynomials.
We test all pairs sharing a polynomial for an isomorphism. No distinct
entries are isomorphic. Together with the orbit sums this proves
completeness independently of the candidate generator.

\stephead{Certifying the gaps.}
To compute \eqref{eq:rook}, start with weight one at the empty set of
occupied columns. Process the rows in order. From a state $U$ keep its
weight at $U$ and send the negative of that weight to $U\cup\{i\}$ for
each unused forbidden column $i$ of this row. After the last row, the
weight at $U$ contributes to $x^{m-|U|}$. This counts every marked
placement once with its sign.

The exact check in \lean{census.py} applies $T_j$ after padding. It tests
the proposed first type against the second and the second against each
of the remaining types. Equality to a proposed vector is accepted only
after an isomorphism test against that core. In all comparisons the
differences are strictly positive through $j=n_0-4$ and vanish beyond.
For example, at $n_0=10$ the first minus second vector is
\[
 (180,1800,3888,2832,857,110,5,0,0,0,0).
\]
For a check on the strict part, here are the componentwise minima of
the second type's margins over all unnamed cores. Each row stops at the
last strict index. Different indices may have different minimizers.
\begin{center}\small
\begin{tabular}{crrrrrrrrr}
\toprule
$n_0\backslash j$ &0&1&2&3&4&5&6&7&8\\\midrule
10 &36&360&720&524&165&22&1& & \\
11 &576&4\,788&9\,936&8\,779&3\,668&725&64&2& \\
12 &8\,640&97\,056&242\,064&232\,416&105\,216&24\,456&2\,964&176&4\\
\bottomrule
\end{tabular}
\end{center}
The $8\,842$ nonempty cores and the empty core exhaust the
possibilities. Lemma~\ref{lem:extend} now propagates every strict gap to
all orders $n_0+3q$. The vanishing for $k\le3$ also follows from the
moment calculation below.
\end{proof}

\clearpage

\section{How four-cycles enter the polynomial}\label{sec:roots}

We must still exclude competitors with core order $m\ge12$.
Instead of enumerating these cores we describe five moments of the
roots of $R_F$ by a single integer, $D$. The identities in this section
hold for \emph{every} cubic forbidden board, including the two
candidates and each of their individual components.

\begin{lemma}[The root data]\label{lem:mom}
The $n$ roots $\lambda_i$ of $R_F$, counted with multiplicity, are real
and belong to $[0,8]$. For $d_F=D(F)/n$ their centered moments are
\begin{equation}\label{eq:mom}
 \left(\frac1n\sum_{i=1}^n(\lambda_i-3)^a\right)_{a=0}^{5}
 =(1,0,6,6,54+4d_F,90+20d_F).
\end{equation}
\end{lemma}

\begin{proof}
We give the path-tree argument to fix the multiplicities and the factor
of two. See Godsil \cite{Godsil}, Ab\'ert, Csikv\'ari and Hubai
\cite[Theorems~2.1--2.3]{ACH}, and Wanless \cite{Walks}.
For a graph $G$ on $v$ vertices let
$\mu_G(u)=\sum_h(-1)^h r_h(G) u^{v-2h}$, where $r_h$ counts matchings.
For our graph $\mu_F(u)=R_F(u^2)$.

\stephead{From a root to a walk.}
The path tree at a vertex $a$ has as vertices the simple paths starting
at $a$, including the path of length zero. A child extends a path by one
edge to a vertex not yet on the path. Separating matchings according to
the edge at $a$, and then counting all possible uncovered vertices, gives
\[
 \frac{\mu_{G-a}}{\mu_G}
 =\left(u-\sum_{b\sim a}\frac{\mu_{G-a-b}}{\mu_{G-a}}\right)^{-1},
 \qquad \mu'_G=\sum_a\mu_{G-a}.
\]
The diagonal entry at the root of $(uI-A_a)^{-1}$ for the path-tree
adjacency matrix $A_a$ obeys the first recursion. Indeed, deleting the
root separates the path trees at $b$ in $G-a$, and taking the Schur
complement gives the displayed inverse. The one-vertex case is $1/u$.
Thus the sum of the diagonal entries at the respective roots equals
$\mu'_G/\mu_G$.

Every zero of $\mu_F$ gives a pole of this sum. Each $A_a$ is real
symmetric and has norm at most $2\sqrt2$. On a parent--child edge use
$2|uv|\le u^2/\sqrt2+\sqrt2\,v^2$, putting the parent first.
The root has at most three children. Every other vertex has at most
two and one parent. Summing proves the norm bound and hence
$0\le\lambda_i\le8$.

Expand both sides at infinity. The coefficient at $u^{-2h-1}$ on the
matrix side counts closed walks of length $2h$ starting at the root.
The two roots $\pm\sqrt{\lambda_i}$ give the factor of two in
\begin{equation}\label{eq:walk}
 p_h(F):=\sum_i\lambda_i^h
   =\frac12\sum_a (A_a^{2h})_{\varnothing,\varnothing}.
\end{equation}
Here $\varnothing$ indexes the length-zero path. In particular the total
is the average of the two sums obtained by starting on each shore of
the bipartite graph.

\clearpage

\stephead{Where the branching can change.}
Compare the walks with $n/3$ copies of $K$, interpreted as a numerical
multiple when $3\nmid n$. The numbers of children at depths zero, one
and two are always $3,2,2$. At depth three the endpoint of a path
$a,b,c,d$ can be adjacent to $a$. If so, returning to $a$ is forbidden
in the path tree. Otherwise the endpoint has a second available child.

\begin{plate}
\begin{tikzpicture}[x=.91cm,y=.8cm]
 \foreach \o/\title in {0/{Closes a square},8.7/{Does not close}}{
  \begin{scope}[shift={(\o,0)}]
   \node[tag] at (2.8,1.25) {\title};
   \draw[Ocean,thick] (0,0)--(1.4,0)--(2.8,0)--(4.2,0);
   \foreach \x/\q/\shape in {0/a/dot,1.4/b/square,2.8/c/dot,4.2/d/square}{
      \node[\shape] at (\x,0) {};
      \node[micro,below] at (\x,-.05) {$\q$};}
   \draw[flow] (4.31,.06)--(5.63,.68);
   \node[target] at (5.74,.73) {};
   \ifdim\o pt=0pt
     \draw[Ember,dashed,thick] (0,.1) to[bend left=22] (4.2,.1);
     \node[note] at (3,-1.13) {one child at depth four};
   \else
     \draw[flow] (4.31,-.06)--(5.63,-.68);
     \node[target] at (5.74,-.73) {};
     \node[note] at (3,-1.13) {two children at depth four};
   \fi
  \end{scope}}
\end{tikzpicture}
\captionof{figure}{Circles and squares indicate the two shores. The
dashed edge uses up the third neighbour of $d$ without extending the
simple path. Every missing closure supplies one extra extension.}
\label{fig:path}
\end{plate}

From one shore there are $3\cdot2\cdot2\,n=12n$ three-edge paths.
Each four-cycle closes four of them, two starts in the shore and two
directions. Thus exactly $12n-4c(F)=4D$ paths have the extra child.
The same count holds from the other shore.

Put $e_h=p_h(F)-(n/3)p_h(K)$. A closed walk of length $2h$ in the
tree is described by its sequence of heights and the child chosen
at each step up. A step down is forced. Up to length six the
branching is fixed. At length eight the only affected shape rises
to height four and descends. Consequently
\begin{equation}\label{eq:diff}
 e_1=e_2=e_3=0,\qquad e_4=4D,\qquad e_5=80D .
\end{equation}
To see the last number, group the height sequences of length ten
that reach height four as follows.

\begin{plate}
\begin{tikzpicture}[x=.39cm,y=.385cm]
 \foreach \x/\lab in {0/{one extra peak},13.3/{two visits to 4},26.6/{height 5}}{
 \begin{scope}[shift={(\x,0)}]
  \draw[guide] (0,0)--(10,0);
  \draw[guide,dashed] (0,4)--(10,4);
  \node[micro,anchor=east] at (0,4){4};
  \node[note] at (5,-1.25){\lab};
 \end{scope}}
 \draw[Ocean,very thick] (0,0)--(1,1) (3,1)--(6,4)--(10,0);
 \draw[Ember,very thick] (1,1)--(2,2)--(3,1);
 \draw[Ocean,very thick] (13.3,0)--(16.3,3) (20.3,3)--(23.3,0);
 \draw[Ember,very thick] (16.3,3)--(17.3,4)--(18.3,3)--(19.3,4)--(20.3,3);
 \draw[Ocean,very thick] (26.6,0)--(30.6,4) (32.6,4)--(36.6,0);
 \draw[Ember,very thick] (30.6,4)--(31.6,5)--(32.6,4);
\end{tikzpicture}
\captionof{figure}{The three contributions to $e_5/(4D)$ are $14,3,3$
when $D>0$. The left panel shows one of six possible insertions.
Orange segments isolate the additional steps.}
\label{fig:dyck}
\end{plate}

\begin{itemize}
\item \emph{One visit to height four, none to height five.}
Insert a two-step peak at height $0,1$ or $2$, before or after the main
ascent and descent. The extra peak returns to its starting node, so its
choices multiply the excess by $2(3+2+2)=14$.
\item \emph{Two visits to height four.}
The two choices at the same depth-three vertex are independent, with
repetition allowed. Each exceptional vertex contributes $2^2-1^2=3$.
\item \emph{Height five.}
There are $48n$ nonbacktracking walks of length five from a fixed shore.
The only possible repetitions close a four-cycle on the first or the
last four edges. Each event counts $8c(F)$ walks, and both together
count $4c(F)$, since the fifth edge then repeats the first. Thus the
simple paths number $48n-12c(F)$, an excess of $12D$ over the $12n$
for complete blocks. Each returns down the tree in exactly one way.
\end{itemize}
\clearpage
The total is $(14+3+3)4D$, proving \eqref{eq:diff}. These differences
are also the cubic case of \cite[Lemma~1]{Sheng}. The centered polynomial
$L(u+3)=u^3-9u-6$ gives moments $(1,0,6,6,54,90)$ on its three roots
after centering. Translation leaves $e_4$ unchanged and replaces $e_5$
by $e_5-15e_4=20D$. This proves \eqref{eq:mom}.
\end{proof}

\begin{corollary}\label{cor:four}
For $k\le3$ all allowed counts coincide. For two forbidden boards of
the same order the difference of their allowed four-rook counts equals
the difference of their forbidden four-cycle counts.
\end{corollary}
\begin{proof}
For regular bipartite graphs the first three matching numbers are
fixed and the fourth is a constant plus the four-cycle count
\cite[Theorem~8.1]{FKM}. To pass from forbidden to allowed counts
we use this calculation through degree five, as supplied by
\eqref{eq:diff}.

Apply Newton's identities to the monic polynomial $R_F$. Its first three
coefficients after the leading term depend only on $n$. The next
coefficient has variable part $-e_4/4=-D$. More explicitly, for
$\Delta=D(F)-D(G)$ the expansion at infinity is
\[
 \log\frac{R_G(x)}{R_F(x)}
 =\sum_{h\ge1}\frac{p_h(F)-p_h(G)}{hx^h}
 =\frac{\Delta}{x^4}+\frac{16\Delta}{x^5}+O(x^{-6}).
\]
Exponentiate and multiply by $R_F=x^n-3nx^{n-1}+\cdots$ to get
\begin{equation}\label{eq:leading}
 R_G-R_F=\Delta x^{n-4}+(16-3n)\Delta x^{n-5}+O(x^{n-6}).
\end{equation}
The functional $T_{n-k}$
ignores powers below $x^{n-k}$ and takes value one on that power.
The assertions follow by Lemma~\ref{lem:read}.
\end{proof}

\subsection{The identity used in both comparisons}\label{sec:square}

A direct truncation after the fifth moment gives no control of the
remaining sign. Instead divide $L(x)^2-L(y)^2$ by $x-y$. The quotient
is a polynomial of degree five in $y$ with leading terms
$y^5+(x-18)y^4$. Sum over the roots of $R=R_F$ and subtract the sum
for $n/3$ copies of $L$. The terms of degree at most three cancel.
By \eqref{eq:diff}, the two highest terms give
$80D+4(x-18)D=4(x+2)D$. Since $L$ vanishes on its own roots,
\begin{equation}\label{eq:key}
 \boxed{\quad
 L(x)^2\left(\frac{R'(x)}{R(x)}-\frac n3\frac{L'(x)}{L(x)}\right)
  =4(x+2)D+\sum_{i=1}^n\frac{L(\lambda_i)^2}{x-\lambda_i} .\quad}
\end{equation}
The equality holds as an identity of rational functions. The square
does two jobs. It leaves a quotient of exactly the degree we can sum,
and makes every residue in the remainder nonnegative. For $x>8$ every
denominator is also positive.

\leanlabel{The identity before dividing by the product}
\begin{Verbatim}
theorem rational (h : Moments r D) (hx : 8 < x) :
    L x ^ 2 * S r x = (n : ℝ) / 3 * L' x * L x + 4*(x+2)*D +
      ∑ i, L (r i)^2 / (x - r i) := by
\end{Verbatim}
Here \lean{S r x} is the sum of the reciprocal distances $1/(x-\lambda_i)$.
The hypothesis \lean{Moments} is precisely the interval and moment
statement in Lemma~\ref{lem:mom}.

\clearpage
\section{A comparison beyond the last possible root}\label{sec:ray}

Write the order of a large-core competitor uniquely as
\[
 n=s+6+3t,\qquad s\in\{6,7,8\},\qquad t\ge0.
\]
The polynomial of the second type is $R_*=E_sL^{2+t}$, with $E_s$ as
below. In residue two we have put one of the complete blocks in $E_8$.
Our goal is to bound $R$ by a polynomial that can be integrated exactly.

\begin{lemma}\label{lem:ray}
Define $W_s=E_s-g_s$ by the following table.
\begin{center}
\begin{tabular}{cclc}
\toprule
$s$ & $E_s$ & $g_s$ & $g_s(8)$\\\midrule
6 & $R_S$   & $8x^2-16x-336$ & $48$\\
7 & $R_T$   & $x(5x^2-25x-160)$ & $-320$\\
8 & $L R_C$ & $x^2(6x^2-48x-64)$ & $-4\,096$\\
\bottomrule
\end{tabular}
\end{center}
For every competitor with $D\ge16$,
\begin{equation}\label{eq:large-ray}
 R(x)\le W_s(x)L(x)^{2+t}\qquad(x\ge8).
\end{equation}
\end{lemma}

\begin{proof}
The number $16$ is the smallest deficit guaranteed by
\eqref{eq:largeD}. A comparator with that deficit should first differ
from $E_s$ in degree $s-4$, by $16-D_*$. Newton's identities at degree
five give the next coefficient $(16-3s)(16-D_*)$. Here $D_*$ denotes
the deficit of the second type. This fixes the first two coefficients of
$g_s$. We retain just one further term of degree $s-6$, chosen so that
the following polynomial test holds.

Set
\begin{equation}\label{eq:polytest}
 V_s=W_s\{s L'L+192(x+2)\}-3W_s'L^2 .
\end{equation}
In the variable $z=x-8$, both $W_s$ and $V_s$ have nonnegative
coefficients. The constant terms of $W_s$ are $5028,21024,92526$.
For example, the first test expands as
\[
 V_6(8+z)=205440+2139264z+1897344z^2+566016z^3
              +70560z^4+3168z^5 .
\]
All six expansions are checked by \lean{tables.py} and in
\lean{RayCases.lean}. Also $L(8+z)=74+66z+15z^2+z^3$.

For $x>8$ all factors in the ratio below are positive. Use
\eqref{eq:key}, discard the nonnegative sum, then use $D\ge16$ to get
\[
 \frac{\df}{\df x}\log\frac{R}{W_sL^{2+t}}
 \ \ge\ \frac{sL'}{3L}+\frac{64(x+2)}{L^2}-\frac{W_s'}{W_s}
 \ =\ \frac{V_s}{3W_sL^2}\ \ge\ 0 .
\]
The numerator and denominator of the ratio are monic of the same degree.
The ratio increases to one and is therefore at most one. Continuity
includes the endpoint eight.
\end{proof}

The negative values of $g_s(8)$ explain why this comparison alone does
not prove that the second type wins. We must integrate, and we still
need to control the entire interval containing the roots.

\clearpage
\section{A uniform bound through the roots}\label{sec:interval}

On $[0,8]$ the factors of $R$ can change sign. Here we pay for the
absolute value. Following the logarithmic envelope approach of Sheng
\cite[\S4]{Sheng}, we bound a sum of logarithms by a polynomial average.
The degree five is dictated by the data in Lemma~\ref{lem:mom}.

\begin{lemma}[The bounded interval]\label{lem:interval}
For every cubic forbidden graph of order $n\ge12$,
\begin{equation}\label{eq:small}
 \int_0^8 e^{-x}|R_F(x)|\df x
 \ \le\ 11\,000\,(17/4)^{n-12}.
\end{equation}
\end{lemma}
\begin{proof}
Divide the integration interval into 64 cells $[a_i,b_i]$ with
$a_i=i/8$, $b_i=(i+1)/8$ and $0\le i<64$. If $x$ is in cell $i$,
the distance to a root $y$ is at most
$t_i(y)=\max(y-a_i,b_i-y)$. Seek a polynomial $p_i$ satisfying
\begin{equation}\label{eq:env}
 \log t_i(y)\le p_i(y-3)\qquad(0\le y\le8).
\end{equation}
The coefficients in row $i$ of \lean{envelopes.tsv}, starting at row zero,
are in ascending degree and have common denominator $10^8$.

\begin{plate}
\begin{tikzpicture}[x=1.55cm,y=.83cm]
 \fill[Mist] (3.25,-2.99) rectangle (3.375,1.84);
 \foreach \y in {-2,-1,0,1}{
  \draw[guide] (0,\y)--(8,\y);
  \node[micro,anchor=east] at (-.055,\y){$\y$};}
 \draw[axis] (0,-3)--(8.32,-3) node[right]{$y$};
 \draw[axis] (0,-3)--(0,1.99);
 \foreach \x in {0,1,...,8}{
 \draw[Slate] (\x,-3)--(\x,-3.12);
 \node[micro,below] at (\x,-3.10){$\x$};}
 % Generated by figures.py from the accompanying data.
\draw[Ember,line width=1.1pt] plot coordinates {(0.00000,1.216395) (0.02500,1.208960) (0.05000,1.201470) (0.07500,1.193922) (0.10000,1.186318) (0.12500,1.178655) (0.15000,1.170933) (0.17500,1.163151) (0.20000,1.155308) (0.22500,1.147402) (0.25000,1.139434) (0.27500,1.131402) (0.30000,1.123305) (0.32500,1.115142) (0.35000,1.106911) (0.37500,1.098612) (0.40000,1.090244) (0.42500,1.081805) (0.45000,1.073294) (0.47500,1.064711) (0.50000,1.056053) (0.52500,1.047319) (0.55000,1.038508) (0.57500,1.029619) (0.60000,1.020651) (0.62500,1.011601) (0.65000,1.002468) (0.67500,0.993252) (0.70000,0.983949) (0.72500,0.974560) (0.75000,0.965081) (0.77500,0.955511) (0.80000,0.945850) (0.82500,0.936093) (0.85000,0.926241) (0.87500,0.916291) (0.90000,0.906240) (0.92500,0.896088) (0.95000,0.885832) (0.97500,0.875469) (1.00000,0.864997) (1.02500,0.854415) (1.05000,0.843720) (1.07500,0.832909) (1.10000,0.821980) (1.12500,0.810930) (1.15000,0.799757) (1.17500,0.788457) (1.20000,0.777029) (1.22500,0.765468) (1.25000,0.753772) (1.27500,0.741937) (1.30000,0.729961) (1.32500,0.717840) (1.35000,0.705570) (1.37500,0.693147) (1.40000,0.680568) (1.42500,0.667829) (1.45000,0.654926) (1.47500,0.641854) (1.50000,0.628609) (1.52500,0.615186) (1.55000,0.601580) (1.57500,0.587787) (1.60000,0.573800) (1.62500,0.559616) (1.65000,0.545227) (1.67500,0.530628) (1.70000,0.515813) (1.72500,0.500775) (1.75000,0.485508) (1.77500,0.470004) (1.80000,0.454255) (1.82500,0.438255) (1.85000,0.421994) (1.87500,0.405465) (1.90000,0.388658) (1.92500,0.371564) (1.95000,0.354172) (1.97500,0.336472) (2.00000,0.318454) (2.02500,0.300105) (2.05000,0.281412) (2.07500,0.262364) (2.10000,0.242946) (2.12500,0.223144) (2.15000,0.202941) (2.17500,0.182322) (2.20000,0.161268) (2.22500,0.139762) (2.25000,0.117783) (2.27500,0.095310) (2.30000,0.072321) (2.32500,0.048790) (2.35000,0.024693) (2.37500,0.000000) (2.40000,-0.025318) (2.42500,-0.051293) (2.45000,-0.077962) (2.47500,-0.105361) (2.50000,-0.133531) (2.52500,-0.162519) (2.55000,-0.192372) (2.57500,-0.223144) (2.60000,-0.254892) (2.62500,-0.287682) (2.65000,-0.321584) (2.67500,-0.356675) (2.70000,-0.393043) (2.72500,-0.430783) (2.75000,-0.470004) (2.77500,-0.510826) (2.80000,-0.553385) (2.82500,-0.597837) (2.85000,-0.644357) (2.87500,-0.693147) (2.90000,-0.744440) (2.92500,-0.798508) (2.95000,-0.855666) (2.97500,-0.916291) (3.00000,-0.980829) (3.02500,-1.049822) (3.05000,-1.123930) (3.07500,-1.203973) (3.10000,-1.290984) (3.12500,-1.386294) (3.15000,-1.491655) (3.17500,-1.609438) (3.20000,-1.742969) (3.22500,-1.897120) (3.25000,-2.079442) (3.27500,-2.302585) (3.30000,-2.590267) (3.31250,-2.772589) (3.32500,-2.590267) (3.35000,-2.302585) (3.37500,-2.079442) (3.40000,-1.897120) (3.42500,-1.742969) (3.45000,-1.609438) (3.47500,-1.491655) (3.50000,-1.386294) (3.52500,-1.290984) (3.55000,-1.203973) (3.57500,-1.123930) (3.60000,-1.049822) (3.62500,-0.980829) (3.65000,-0.916291) (3.67500,-0.855666) (3.70000,-0.798508) (3.72500,-0.744440) (3.75000,-0.693147) (3.77500,-0.644357) (3.80000,-0.597837) (3.82500,-0.553385) (3.85000,-0.510826) (3.87500,-0.470004) (3.90000,-0.430783) (3.92500,-0.393043) (3.95000,-0.356675) (3.97500,-0.321584) (4.00000,-0.287682) (4.02500,-0.254892) (4.05000,-0.223144) (4.07500,-0.192372) (4.10000,-0.162519) (4.12500,-0.133531) (4.15000,-0.105361) (4.17500,-0.077962) (4.20000,-0.051293) (4.22500,-0.025318) (4.25000,0.000000) (4.27500,0.024693) (4.30000,0.048790) (4.32500,0.072321) (4.35000,0.095310) (4.37500,0.117783) (4.40000,0.139762) (4.42500,0.161268) (4.45000,0.182322) (4.47500,0.202941) (4.50000,0.223144) (4.52500,0.242946) (4.55000,0.262364) (4.57500,0.281412) (4.60000,0.300105) (4.62500,0.318454) (4.65000,0.336472) (4.67500,0.354172) (4.70000,0.371564) (4.72500,0.388658) (4.75000,0.405465) (4.77500,0.421994) (4.80000,0.438255) (4.82500,0.454255) (4.85000,0.470004) (4.87500,0.485508) (4.90000,0.500775) (4.92500,0.515813) (4.95000,0.530628) (4.97500,0.545227) (5.00000,0.559616) (5.02500,0.573800) (5.05000,0.587787) (5.07500,0.601580) (5.10000,0.615186) (5.12500,0.628609) (5.15000,0.641854) (5.17500,0.654926) (5.20000,0.667829) (5.22500,0.680568) (5.25000,0.693147) (5.27500,0.705570) (5.30000,0.717840) (5.32500,0.729961) (5.35000,0.741937) (5.37500,0.753772) (5.40000,0.765468) (5.42500,0.777029) (5.45000,0.788457) (5.47500,0.799757) (5.50000,0.810930) (5.52500,0.821980) (5.55000,0.832909) (5.57500,0.843720) (5.60000,0.854415) (5.62500,0.864997) (5.65000,0.875469) (5.67500,0.885832) (5.70000,0.896088) (5.72500,0.906240) (5.75000,0.916291) (5.77500,0.926241) (5.80000,0.936093) (5.82500,0.945850) (5.85000,0.955511) (5.87500,0.965081) (5.90000,0.974560) (5.92500,0.983949) (5.95000,0.993252) (5.97500,1.002468) (6.00000,1.011601) (6.02500,1.020651) (6.05000,1.029619) (6.07500,1.038508) (6.10000,1.047319) (6.12500,1.056053) (6.15000,1.064711) (6.17500,1.073294) (6.20000,1.081805) (6.22500,1.090244) (6.25000,1.098612) (6.27500,1.106911) (6.30000,1.115142) (6.32500,1.123305) (6.35000,1.131402) (6.37500,1.139434) (6.40000,1.147402) (6.42500,1.155308) (6.45000,1.163151) (6.47500,1.170933) (6.50000,1.178655) (6.52500,1.186318) (6.55000,1.193922) (6.57500,1.201470) (6.60000,1.208960) (6.62500,1.216395) (6.65000,1.223775) (6.67500,1.231101) (6.70000,1.238374) (6.72500,1.245594) (6.75000,1.252763) (6.77500,1.259880) (6.80000,1.266948) (6.82500,1.273965) (6.85000,1.280934) (6.87500,1.287854) (6.90000,1.294727) (6.92500,1.301553) (6.95000,1.308333) (6.97500,1.315067) (7.00000,1.321756) (7.02500,1.328400) (7.05000,1.335001) (7.07500,1.341558) (7.10000,1.348073) (7.12500,1.354546) (7.15000,1.360977) (7.17500,1.367366) (7.20000,1.373716) (7.22500,1.380025) (7.25000,1.386294) (7.27500,1.392525) (7.30000,1.398717) (7.32500,1.404871) (7.35000,1.410987) (7.37500,1.417066) (7.40000,1.423108) (7.42500,1.429114) (7.45000,1.435085) (7.47500,1.441019) (7.50000,1.446919) (7.52500,1.452784) (7.55000,1.458615) (7.57500,1.464412) (7.60000,1.470176) (7.62500,1.475907) (7.65000,1.481605) (7.67500,1.487270) (7.70000,1.492904) (7.72500,1.498506) (7.75000,1.504077) (7.77500,1.509618) (7.80000,1.515127) (7.82500,1.520607) (7.85000,1.526056) (7.87500,1.531476) (7.90000,1.536867) (7.92500,1.542229) (7.95000,1.547563) (7.97500,1.552868) (8.00000,1.558145)};
\draw[Ocean,line width=1.1pt] plot coordinates {(0.00000,1.217395) (0.02500,1.222689) (0.05000,1.227081) (0.07500,1.230594) (0.10000,1.233254) (0.12500,1.235084) (0.15000,1.236109) (0.17500,1.236350) (0.20000,1.235833) (0.22500,1.234579) (0.25000,1.232611) (0.27500,1.229951) (0.30000,1.226622) (0.32500,1.222644) (0.35000,1.218039) (0.37500,1.212828) (0.40000,1.207032) (0.42500,1.200670) (0.45000,1.193764) (0.47500,1.186333) (0.50000,1.178396) (0.52500,1.169973) (0.55000,1.161083) (0.57500,1.151744) (0.60000,1.141974) (0.62500,1.131792) (0.65000,1.121216) (0.67500,1.110263) (0.70000,1.098949) (0.72500,1.087294) (0.75000,1.075312) (0.77500,1.063020) (0.80000,1.050435) (0.82500,1.037572) (0.85000,1.024447) (0.87500,1.011076) (0.90000,0.997473) (0.92500,0.983654) (0.95000,0.969632) (0.97500,0.955422) (1.00000,0.941039) (1.02500,0.926495) (1.05000,0.911805) (1.07500,0.896982) (1.10000,0.882039) (1.12500,0.866989) (1.15000,0.851844) (1.17500,0.836616) (1.20000,0.821319) (1.22500,0.805962) (1.25000,0.790559) (1.27500,0.775120) (1.30000,0.759657) (1.32500,0.744180) (1.35000,0.728701) (1.37500,0.713229) (1.40000,0.697775) (1.42500,0.682348) (1.45000,0.666959) (1.47500,0.651618) (1.50000,0.636332) (1.52500,0.621112) (1.55000,0.605966) (1.57500,0.590904) (1.60000,0.575932) (1.62500,0.561061) (1.65000,0.546297) (1.67500,0.531649) (1.70000,0.517124) (1.72500,0.502729) (1.75000,0.488473) (1.77500,0.474361) (1.80000,0.460400) (1.82500,0.446598) (1.85000,0.432961) (1.87500,0.419495) (1.90000,0.406205) (1.92500,0.393098) (1.95000,0.380180) (1.97500,0.367455) (2.00000,0.354930) (2.02500,0.342609) (2.05000,0.330497) (2.07500,0.318599) (2.10000,0.306920) (2.12500,0.295463) (2.15000,0.284234) (2.17500,0.273236) (2.20000,0.262472) (2.22500,0.251948) (2.25000,0.241666) (2.27500,0.231629) (2.30000,0.221842) (2.32500,0.212306) (2.35000,0.203025) (2.37500,0.194001) (2.40000,0.185238) (2.42500,0.176737) (2.45000,0.168501) (2.47500,0.160532) (2.50000,0.152832) (2.52500,0.145402) (2.55000,0.138245) (2.57500,0.131362) (2.60000,0.124754) (2.62500,0.118423) (2.65000,0.112369) (2.67500,0.106594) (2.70000,0.101099) (2.72500,0.095883) (2.75000,0.090949) (2.77500,0.086295) (2.80000,0.081924) (2.82500,0.077834) (2.85000,0.074026) (2.87500,0.070499) (2.90000,0.067254) (2.92500,0.064291) (2.95000,0.061608) (2.97500,0.059206) (3.00000,0.057084) (3.02500,0.055241) (3.05000,0.053675) (3.07500,0.052387) (3.10000,0.051375) (3.12500,0.050638) (3.15000,0.050175) (3.17500,0.049984) (3.20000,0.050064) (3.22500,0.050413) (3.25000,0.051030) (3.27500,0.051912) (3.30000,0.053059) (3.31250,0.053730) (3.32500,0.054467) (3.35000,0.056136) (3.37500,0.058062) (3.40000,0.060244) (3.42500,0.062679) (3.45000,0.065366) (3.47500,0.068301) (3.50000,0.071482) (3.52500,0.074906) (3.55000,0.078571) (3.57500,0.082475) (3.60000,0.086613) (3.62500,0.090984) (3.65000,0.095584) (3.67500,0.100410) (3.70000,0.105460) (3.72500,0.110730) (3.75000,0.116217) (3.77500,0.121917) (3.80000,0.127828) (3.82500,0.133946) (3.85000,0.140267) (3.87500,0.146788) (3.90000,0.153506) (3.92500,0.160417) (3.95000,0.167517) (3.97500,0.174803) (4.00000,0.182271) (4.02500,0.189917) (4.05000,0.197738) (4.07500,0.205729) (4.10000,0.213888) (4.12500,0.222209) (4.15000,0.230689) (4.17500,0.239324) (4.20000,0.248110) (4.22500,0.257043) (4.25000,0.266119) (4.27500,0.275335) (4.30000,0.284685) (4.32500,0.294166) (4.35000,0.303774) (4.37500,0.313504) (4.40000,0.323353) (4.42500,0.333317) (4.45000,0.343390) (4.47500,0.353570) (4.50000,0.363851) (4.52500,0.374230) (4.55000,0.384703) (4.57500,0.395265) (4.60000,0.405912) (4.62500,0.416640) (4.65000,0.427445) (4.67500,0.438323) (4.70000,0.449269) (4.72500,0.460280) (4.75000,0.471351) (4.77500,0.482478) (4.80000,0.493656) (4.82500,0.504883) (4.85000,0.516154) (4.87500,0.527465) (4.90000,0.538811) (4.92500,0.550189) (4.95000,0.561595) (4.97500,0.573024) (5.00000,0.584474) (5.02500,0.595940) (5.05000,0.607418) (5.07500,0.618904) (5.10000,0.630395) (5.12500,0.641886) (5.15000,0.653375) (5.17500,0.664857) (5.20000,0.676329) (5.22500,0.687787) (5.25000,0.699228) (5.27500,0.710649) (5.30000,0.722045) (5.32500,0.733413) (5.35000,0.744751) (5.37500,0.756054) (5.40000,0.767320) (5.42500,0.778546) (5.45000,0.789728) (5.47500,0.800863) (5.50000,0.811949) (5.52500,0.822982) (5.55000,0.833960) (5.57500,0.844880) (5.60000,0.855739) (5.62500,0.866535) (5.65000,0.877265) (5.67500,0.887926) (5.70000,0.898517) (5.72500,0.909035) (5.75000,0.919477) (5.77500,0.929842) (5.80000,0.940128) (5.82500,0.950333) (5.85000,0.960454) (5.87500,0.970490) (5.90000,0.980440) (5.92500,0.990301) (5.95000,1.000073) (5.97500,1.009753) (6.00000,1.019341) (6.02500,1.028836) (6.05000,1.038235) (6.07500,1.047539) (6.10000,1.056747) (6.12500,1.065857) (6.15000,1.074869) (6.17500,1.083783) (6.20000,1.092598) (6.22500,1.101314) (6.25000,1.109931) (6.27500,1.118448) (6.30000,1.126865) (6.32500,1.135184) (6.35000,1.143403) (6.37500,1.151524) (6.40000,1.159547) (6.42500,1.167473) (6.45000,1.175303) (6.47500,1.183037) (6.50000,1.190677) (6.52500,1.198224) (6.55000,1.205679) (6.57500,1.213044) (6.60000,1.220320) (6.62500,1.227510) (6.65000,1.234615) (6.67500,1.241637) (6.70000,1.248579) (6.72500,1.255443) (6.75000,1.262231) (6.77500,1.268947) (6.80000,1.275593) (6.82500,1.282172) (6.85000,1.288687) (6.87500,1.295142) (6.90000,1.301541) (6.92500,1.307886) (6.95000,1.314182) (6.97500,1.320433) (7.00000,1.326643) (7.02500,1.332816) (7.05000,1.338957) (7.07500,1.345071) (7.10000,1.351162) (7.12500,1.357236) (7.15000,1.363298) (7.17500,1.369353) (7.20000,1.375407) (7.22500,1.381466) (7.25000,1.387535) (7.27500,1.393622) (7.30000,1.399732) (7.32500,1.405872) (7.35000,1.412049) (7.37500,1.418269) (7.40000,1.424541) (7.42500,1.430871) (7.45000,1.437267) (7.47500,1.443736) (7.50000,1.450288) (7.52500,1.456929) (7.55000,1.463669) (7.57500,1.470515) (7.60000,1.477478) (7.62500,1.484566) (7.65000,1.491787) (7.67500,1.499153) (7.70000,1.506672) (7.72500,1.514355) (7.75000,1.522211) (7.77500,1.530251) (7.80000,1.538486) (7.82500,1.546926) (7.85000,1.555583) (7.87500,1.564468) (7.90000,1.573593) (7.92500,1.582969) (7.95000,1.592608) (7.97500,1.602523) (8.00000,1.612726)};

 \node[note,text=Ocean] at (3.93,1.48) {$p_{26}(y-3)$};
 \draw[link] (3.95,1.17)--(4.21,.39);
 \node[note,text=Ember] at (5.61,-1.66) {$\log t_{26}(y)$};
 \draw[cross] (4.97,-1.66)--(3.52,-1.44);
 \node[micro,anchor=west] at (3.49,-2.6) {cell $[3.25,3.375]$};
\end{tikzpicture}
\captionof{figure}{One row of the certificate. The shaded strip locates
$x$, while the horizontal axis ranges over all possible roots $y$. The
blue polynomial controls even the roots far outside that strip.
The continuous inequality is checked on intervals, independently of
the sampling used to draw the curves.}
\label{fig:env}
\end{plate}

Let $Y$ be uniform on the $n$ roots with multiplicity. If $p_i(u)=
\sum_{\ell=0}^5 p_{i\ell}u^\ell$, its mean $A_i(d)=\E p_i(Y-3)$ is
affine in $d=D/n\in[0,3]$ and equals
\[
 A_i(d)=p_{i0}+6p_{i2}+6p_{i3}+(54+4d)p_{i4}+(90+20d)p_{i5}.
\]
Multiplying $|x-\lambda_\ell|\le\exp p_i(\lambda_\ell-3)$ over the roots
gives $|R_F(x)|\le e^{nA_i(d)}$. This step also works at a root.

\stephead{One row by hand.}
The coefficients used in Figure~\ref{fig:env}, multiplied by $10^8$, are
\[
 (5\,708\,392,-7\,931\,031,22\,321\,624,-853\,955,-1\,169\,953,152\,046).
\]
Substitution gives $A_{26}(0)=0.85021084$ and $A_{26}(3)=0.80104408$.
Thus for this cell alone we may use $\exp(0.85021084n)$ uniformly.
For the sum of all cells we keep the same $d$ throughout, which avoids
paying separately for incompatible worst cases.

\clearpage

\stephead{Two checks at each endpoint.}
At $d=0,3$ the 64 rows satisfy
\begin{equation}\label{eq:cash}
 e^{A_i(d)}<\frac{17}{4},\qquad
 C(d):=(1-e^{-1/8})\sum_{i=0}^{63}\exp(12A_i(d)-a_i)<11\,000.
\end{equation}
Both left sides are convex functions of $d$, so their endpoint bounds
hold throughout $[0,3]$. In each cell, factor $e^{nA_i}$ as
$e^{12A_i}e^{(n-12)A_i}$ and integrate $e^{-x}$. Summing gives
\eqref{eq:small}, once we certify \eqref{eq:env} and \eqref{eq:cash}.

\begin{plate}
\begin{tikzpicture}[x=1.43cm,y=.305cm]
 \foreach \y in {0,5,10}{
 \draw[guide] (0,\y)--(8,\y);
 \node[micro,anchor=east] at (-.08,\y){$\y$};}
 \draw[axis] (0,0)--(8.42,0);
 \draw[axis] (0,0)--(0,12.45);
 \foreach \x in {0,1,...,8}{\node[micro,below] at (\x,-.06){$\x$};}
 \draw[Ink,densely dashed] (0,11)--(8.04,11) node[anchor=west,micro] {limit $11$};
 % Generated by figures.py from the accompanying data.
\draw[Ocean,line width=1.1pt] plot coordinates {(0.00000,0.000000) (0.12500,0.202347) (0.25000,0.368783) (0.37500,0.557690) (0.50000,0.719438) (0.62500,0.834353) (0.75000,0.904585) (0.87500,0.948868) (1.00000,0.981301) (1.12500,1.008848) (1.25000,1.035582) (1.37500,1.064438) (1.50000,1.098008) (1.62500,1.133777) (1.75000,1.167249) (1.87500,1.195885) (2.00000,1.219652) (2.12500,1.243304) (2.25000,1.268326) (2.37500,1.296363) (2.50000,1.329172) (2.62500,1.368709) (2.75000,1.417173) (2.87500,1.476878) (3.00000,1.550050) (3.12500,1.638649) (3.25000,1.744066) (3.37500,1.866950) (3.50000,2.006903) (3.62500,2.162653) (3.75000,2.331150) (3.87500,2.507568) (4.00000,2.686547) (4.12500,2.862597) (4.25000,3.029715) (4.37500,3.183210) (4.50000,3.324135) (4.62500,3.453782) (4.75000,3.573730) (4.87500,3.685701) (5.00000,3.791606) (5.12500,3.890080) (5.25000,3.967619) (5.37500,4.025891) (5.50000,4.067332) (5.62500,4.096873) (5.75000,4.119371) (5.87500,4.136746) (6.00000,4.150720) (6.12500,4.162683) (6.25000,4.174003) (6.37500,4.186003) (6.50000,4.200418) (6.62500,4.219810) (6.75000,4.248156) (6.87500,4.291841) (7.00000,4.360632) (7.12500,4.469247) (7.25000,4.638581) (7.37500,4.898739) (7.50000,5.280838) (7.62500,5.819649) (7.75000,6.550132) (7.87500,7.528643) (8.00000,8.911507)};
\node[dot] at (0.00000,0.000000) {};
\node[dot] at (1.00000,0.981301) {};
\node[dot] at (2.00000,1.219652) {};
\node[dot] at (3.00000,1.550050) {};
\node[dot] at (4.00000,2.686547) {};
\node[dot] at (5.00000,3.791606) {};
\node[dot] at (6.00000,4.150720) {};
\node[dot] at (7.00000,4.360632) {};
\node[dot] at (8.00000,8.911507) {};
\draw[Ember,line width=1.1pt] plot coordinates {(0.00000,0.000000) (0.12500,0.137261) (0.25000,0.261448) (0.37500,0.454708) (0.50000,0.673960) (0.62500,0.876996) (0.75000,1.039162) (0.87500,1.158678) (1.00000,1.256629) (1.12500,1.345368) (1.25000,1.432471) (1.37500,1.523060) (1.50000,1.620902) (1.62500,1.737324) (1.75000,1.871555) (1.87500,2.016711) (2.00000,2.157672) (2.12500,2.273104) (2.25000,2.369036) (2.37500,2.450333) (2.50000,2.521301) (2.62500,2.585473) (2.75000,2.645631) (2.87500,2.704051) (3.00000,2.762651) (3.12500,2.823051) (3.25000,2.886685) (3.37500,2.954803) (3.50000,3.028545) (3.62500,3.108732) (3.75000,3.193528) (3.87500,3.279733) (4.00000,3.364056) (4.12500,3.443415) (4.25000,3.515685) (4.37500,3.582676) (4.50000,3.645777) (4.62500,3.706440) (4.75000,3.766119) (4.87500,3.826361) (5.00000,3.888786) (5.12500,3.957325) (5.25000,4.042852) (5.37500,4.145787) (5.50000,4.265648) (5.62500,4.393187) (5.75000,4.518759) (5.87500,4.643578) (6.00000,4.768556) (6.12500,4.895448) (6.25000,5.025006) (6.37500,5.159439) (6.50000,5.301309) (6.62500,5.454808) (6.75000,5.627019) (6.87500,5.827720) (7.00000,6.070891) (7.12500,6.374546) (7.25000,6.762816) (7.37500,7.244247) (7.50000,7.817974) (7.62500,8.471383) (7.75000,9.173236) (7.87500,9.899719) (8.00000,10.939072)};
\node[square] at (0.00000,0.000000) {};
\node[square] at (1.00000,1.256629) {};
\node[square] at (2.00000,2.157672) {};
\node[square] at (3.00000,2.762651) {};
\node[square] at (4.00000,3.364056) {};
\node[square] at (5.00000,3.888786) {};
\node[square] at (6.00000,4.768556) {};
\node[square] at (7.00000,6.070891) {};
\node[square] at (8.00000,10.939072) {};

 \node[note,anchor=west,text=Ocean] at (8.04,8.5){$d=0$};
 \node[note,anchor=west,text=Ember] at (8.04,10.05){$d=3$};
 \node[micro] at (4,-2.3){right endpoint of the last cell included};
 \node[micro,rotate=90] at (-.68,5.7){thousands};
\end{tikzpicture}
\captionof{figure}{Cumulative rational upper bounds for $C(d)$, in
thousands. The final totals are $8\,911.506824$ (circles) and
$10\,939.072323$ (squares). The latter leaves less than one percent
of the permitted bound unused.}
\label{fig:sums}
\end{plate}

\stephead{A rational test on a whole subinterval.}
For a fixed cell abbreviate $t=t_i$. On $[u,v]\subset[0,8]$ put
$\theta=(y-u)/(v-u)$ and express $p_i(y-3)$ in the degree-five Bernstein
basis. Its coefficients $c_h$ and the associated nodes $y_h$ satisfy
\[
 p_i(y-3)=\sum_{h=0}^{5} c_h\binom5h\theta^h(1-\theta)^{5-h},
 \qquad y_h=u+(v-u)h/5 .
\]
Set $w=t((u+v)/2)>0$ and $q=\min_h(c_h+1-t(y_h)/w)$.
If $e^q\ge w$, then the nonnegative Bernstein weights, which sum to one
and have mean node $y$, give
\[
 t(y)\le\sum_h t(y_h)\binom5h\theta^h(1-\theta)^{5-h}
 \le w\{1+p_i(y-3)-q\}\le e^{p_i(y-3)} .
\]
The first step is convexity and the last uses $1+z\le e^z$.
Starting at $[0,8]$, bisect any interval that fails the sufficient test.

\stephead{No rounded logarithms.}
Let $P_{15}(z)=\sum_{\ell=0}^{15}z^\ell/\ell!$. Taylor's remainder gives
$P_{15}(z)\le e^z$ for all real $z$. We test $w\le P_{15}(\min(q,3))$.
For upper bounds use $e^z\le P_{15}(-z/8)^{-8}$ after verifying that the
denominator base is positive. The rational computation in
\lean{intervals.py} covers $1\,552$ leaves in total. Rounding each
upper summand of $C(d)$ strictly up to the next millionth gives
Figure~\ref{fig:sums}. This proves both required inequalities.
\end{proof}

\clearpage
\section{At most three empty rows}\label{sec:integral}

The order-nine example has a useful general form. Adjoin a full forbidden
square of order $j$. A complete placement on the enlarged board chooses
an old placement with $j$ empty rows and columns, then two bijections of
size $j$. If $H_j=R_{J_j}$, including $H_0=1$, this gives
\begin{equation}\label{eq:weight}
 \intt{0} H_j(x)R_F(x)\df x
   =\per\left(\overline{F\oplus J_j}\right)
   =(j!)^2 r_{n-j}(\al F)=j!\,f_j(R_F).
\end{equation}
The first four weights are particularly well adapted to the interval
$[0,8]$.
\[
\begin{array}{c|rrrr}
 j&0&1&2&3\\\hline
 H_j(x)&1&x-1&x^2-4x+2&L(x)\\
 B_j=H_j(8)&1&7&34&74
\end{array}
\]

\begin{lemma}\label{lem:low}
If $m\ge12$ and $0\le j\le3$, then $f_j(R_F)< f_j(R_*)$.
\end{lemma}

\begin{proof}
Each weight is positive and nondecreasing on $[8,\infty)$.
On the remaining interval $|H_j|\le B_j$. For the cubic use
$74-L(x)=(8-x)(x^2-x+10)$ and
$L(x)+74=x(x-9/2)^2-9x/4+68$. The other bounds follow by completing
a square or inspecting a linear function.

\begin{plate}
\begin{tikzpicture}[x=.91cm,y=1cm]
 \fill[Mist] (0,0) rectangle (8,1);
 \fill[Ember!12] (8,0) rectangle (10,1);
 \fill[Pine!12] (10,0) rectangle (15.5,1);
 \draw[axis] (0,0)--(16,0) node[right]{$x$};
 \foreach \x in {0,8,10}{\draw[Slate] (\x,-.1)--(\x,1.11);
  \node[below,micro] at (\x,-.11) {$\x$};}
 \node[note] at (4,.5){use an absolute bound};
 \node[note] at (9,.5){loss};
 \node[note] at (12.75,.5){guaranteed gain};
 \node[note] at (3.9,1.56){$|H_j|\le B_j$};
 \node[note] at (8.3,1.56){$L\le274$};
 \node[note] at (12.8,1.56){$L\ge274,\; g_s\ge0$};
\end{tikzpicture}
\captionof{figure}{The three intervals used for the comparison. On
$[8,10]$ only a possible loss needs to be charged. Each extra full block
multiplies the gain on the right by at least 274 and any such loss by at
most 274.}
\label{fig:intervals}
\end{plate}

We can integrate polynomials exactly, even from a shifted endpoint.
For a polynomial $Q$ put
\begin{equation}\label{eq:shift}
 I_h(Q)=\sum_{a\ge0}a!\,[z^a]Q(h+z),\qquad
 \intt h Q(x)\df x=e^{-h}I_h(Q) .
\end{equation}
The identity is just the change of variable $x=h+z$.
We must compare a positive difference with an error of order
$B_j(17/4)^{n-12}$. At the first three orders we use the exact integral
of the second type. This saves an entire error term on the left interval.

\stephead{Why the distinction matters at $n=12$.}
With $s=6$ and $j=0$ the exact value for the second type is
$17\,909\,712$. The competitor's contribution from the ray is at most
$e^{-8}\cdot53\,347\,153\,808$. The difference exceeds $13\,735$,
enough to cover a single error of $11\,000$. The same calculation
would not justify subtracting $22\,000$. At larger orders we can
afford to bound both left-hand integrals in absolute value.

\clearpage

\stephead{Orders 12, 13, 14.}
Here $t=0$. The integral of $H_j R_*$ over the full ray, with weight
$e^{-x}$, minus the upper bound for the competitor over $[8,\infty)$ is
\[
 A_{sj}=I_0(H_j E_s L^2)-e^{-8} I_8(H_j W_s L^2).
\]
To conclude, subtract at most $11\,000 B_j(17/4)^{s-6}$ by
Lemma~\ref{lem:interval}. Each entry below is a strict lower bound on
$A_{sj}$ and already exceeds this last quantity.

\begin{center}
\begin{tabular}{rrrrr}
\toprule
$s$ & $j=0$ & $j=1$ & $j=2$ & $j=3$\\
\midrule
6 &13\,735 &146\,792 &1\,448\,044 &12\,801\,863\\
7 &69\,383 &854\,001 &9\,614\,148 &97\,205\,888\\
8 &813\,123 &11\,269\,204 &141\,784\,348 &1\,595\,064\,646\\
\bottomrule
\end{tabular}
\end{center}

\stephead{All larger orders.}
Let $t\ge1$. On $[8,\infty)$, Lemma~\ref{lem:ray} gives
$H_j(R_*-R)\ge H_j g_s L^{2+t}$. Define
\[
 B_s' = e^{-10} I_{10}(g_s L^3)
       -2e^{-8}274^3\max(0,-g_s(8)).
\]
For $x\ge10$, $g_s(x)\ge0$, $L(x)\ge L(10)=274$ and
$H_j(x)\ge H_j(10)$. Hence this part of the weighted integral is
bounded below by $H_j(10)274^{t-1}$ times the first term of $B_s'$.

For $8\le x\le10$ the polynomials $g_s$ are nondecreasing, as seen by
expanding about eight. Any negative contribution has magnitude at most
$2e^{-8} H_j(10)274^{2+t}\max(0,-g_s(8))$. Thus
\[
 \intt8 H_j(x)(R_*(x)-R(x))\df x
 \ \ge\ H_j(10)\,274^{t-1} B_s'.
\]
The two signs were handled separately so that the factors were bounded
in the correct directions. By \eqref{eq:shift} and the same rational
exponential bounds used above,
\[
\begin{array}{c|rrr}
 s&6&7&8\\\hline
 \text{strict lower bound for } B_s'&
 12\,444\,306&91\,805\,191&1\,534\,986\,456
\end{array}
\]
In particular $B_s'>22\,000(17/4)^{s-3}$. On $[0,8]$ the two absolute
integrals together cost at most $22\,000 B_j(17/4)^{n-12}$. Since
\[
 n-12=s-3+3(t-1),\qquad H_j(10)\ge B_j,\qquad 274>(17/4)^3,
\]
the gain strictly exceeds the cost for every $t\ge1$. Apply
\eqref{eq:weight} to finish.
\end{proof}

Together with Lemma~\ref{lem:small}, the case $j=0$ already proves the
full permanent assertion, including uniqueness. Lean checks the twelve base comparisons and the three
propagation inequalities. The scripts \lean{placements.py} and
\lean{tables.py} compute the printed lower bounds.

\clearpage
\section{Four or more empty rows}\label{sec:high}

For larger $j$ the weights $H_j$ can have zeros to the right of eight.
The argument on the ray loses its sign. We use \eqref{eq:key} again,
this time at infinity. The first two coefficients of the difference
will pay for all later ones.

\subsection{Why translate by three?}

Let $r=n-4$ and $\delta=D-D_*$, so $r\ge8$ and $\delta\ge7$ by
\eqref{eq:largeD}. From \eqref{eq:leading} the coefficient after the
leading one in $R_*-R$ is $(16-3n)\delta$, large and negative. Writing
$y=x-3$ changes the same two terms to
\[
 \delta y^r + \{3r+16-3n\}\delta y^{r-1}
   =\delta(y^r+4y^{r-1}).
\]
The translation also makes the mean of the translated roots zero.
We need to ensure that applying $f_j$ to powers of $y$ preserves
enough of this advantage.

\begin{lemma}[The centered powers]\label{lem:power}
Write $A(h,j)=f_j((x-3)^h)$. For $j\ge3$ the numbers $A(h,j)$ are
nonnegative, and positive precisely when $h\ge j$. For $j\ge4$,
\begin{equation}\label{eq:monotone}
 (h+1)A(h,j)\le A(h+1,j),\qquad
 \fa ri A(r-i,j)\le A(r,j)\quad(0\le i\le r).
\end{equation}
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:read} to the exponential series in a formal
variable $z$. The generating function is
\begin{align*}
 \sum_{h\ge0}\frac{A(h,j)}{h!}z^h
 &=e^{-3z}\sum_{a\ge j}\binom aj z^a\\
 &=\frac{z^j e^{-3z}}{(1-z)^{j+1}}
 =z^j\exp\left((j-2)z+(j+1)\sum_{a\ge2}\frac{z^a}a\right).
\end{align*}
For $j\ge3$ the linear term in the exponent is positive and the others
are nonnegative. Every coefficient from $z^j$ on is therefore positive.
For $j\ge4$ multiply the series by $1-z$. The result is $z$ times the
series for $j-1$, which is coefficientwise nonnegative. Comparing adjacent
coefficients and iterating gives \eqref{eq:monotone}.
\end{proof}

\leanlabel{The growth rule used to sum the error}
\begin{Verbatim}
theorem growth (r j : ℕ) (hj : 4 ≤ j) :
    ((r:ℤ)+1) * A r j ≤ A (r+1) j := by
\end{Verbatim}
The proof in \lean{Centered.lean} establishes the same rule by integer
recurrences. In particular, it derives
$A(h+1,j)=(h+1)(A(h,j)+A(h,j-1))$ for $j\ge1$.

\begin{plate}
\begin{tikzpicture}[x=1cm,y=1cm]
 \foreach \j/\y in {3/0,4/-1.07}
   \node[note,anchor=east] at (1.4,\y){$j=\j$};
 \foreach \h/\a/\b [count=\i from 0] in
   {4/1/1,5/{5/2}/2,6/{7/2}/{9/2},7/{43/8}/8,8/{299/40}/{107/8}}{
   \pgfmathsetmacro{\x}{2.52+2.78*\i}
   \node[micro] at (\x,.69){$h=\h$};
   \node[text=Ocean] at (\x,0){$\a$};
   \node[text=Pine] at (\x,-1.07){$\b$};
   \ifnum\i<4
     \draw[link] (\x+.53,-.11)--(\x+2.2,-.91);
     \draw[flow] (\x+.53,-1.07)--(\x+2.2,-1.07);
   \fi}
\end{tikzpicture}
\captionof{figure}{Values of $A(h,j)/h!$. Each bottom entry after the
first is the sum of the two incoming terms. For example,
$2+5/2=9/2$. Dropping the positive diagonal contribution gives the
first inequality of \eqref{eq:monotone}.}
\end{plate}

\clearpage
\subsection{The size of the squared remainder}

To use \eqref{eq:monotone} we need bounds for all coefficients of the
difference, not just the two leading ones. The difficulty is that both
products have $n$ roots, while the difference in their deficits can stay
bounded as $n$ grows. The key is to charge the squared remainder only
to the core.

Write $a_i=\lambda_i-3\in[-3,5]$ and
\[
 \nu_F=\sum_i L(\lambda_i)^2,\qquad
 \nu_*=\sum_i L(\lambda_i^*)^2 ,
\]
using stars for the second type. Complete blocks contribute zero to
both sums. Thus $\nu_F$ can be computed on the $m$ roots of the core.

\begin{lemma}\label{lem:res}
We have $\nu_F\le155D$, $\nu_*\le696$ and
$\nu_F+\nu_*\le504\delta$.
\end{lemma}
\begin{proof}
The available moments stop in degree five. To cancel the leading term
of the square without decreasing it on $[-3,5]$, add a nonnegative
multiple of $(u+3)(5-u)$. The following identity does this with small integer coefficients.
\begin{align*}
 &(u^3-9u-6)^2+(u+3)(5-u)(u^2-2u-4)^2\\
 &\hspace{20mm}=6u^5-7u^4-96u^3+37u^2+380u+276 .
\end{align*}
Sum over the centered roots of the core. By \eqref{eq:mom} the right
side sums to $84m+92D$. Lemma~\ref{lem:loss} gives $m\le3D/4$, proving
the first bound.

For the three second types, Newton's identities applied to $E_6,E_7,E_8$
give $\nu_*=528,696,570$, respectively. As a check, with
$E_6=x^6+b_1 x^5+\cdots+b_6$ one computes
$p_i=-i b_i-\sum_{h=1}^{i-1}b_h p_{i-h}$ for $1\le i\le6$ and takes
the scalar product of $(6,p_1,\ldots,p_6)$ with the ascending
coefficients of $L^2$. The other two calculations are identical with
$p_0=7,8$. Finally $D_*\le11$ and $\delta\ge7$, so
\[
 \nu_F+\nu_*\le155\delta+155\cdot11+696
          =155\delta+2401\le504\delta .
\]
\end{proof}

\leanlabel{The residual estimate}
\begin{Verbatim}
theorem residual (h : Moments r D) (hm : 4*(m:ℝ) ≤ 3*D) :
    ∑ i, L (r i) ^ 2 ≤ 155*D := by
\end{Verbatim}
The variable \lean{r} here is the list of $m$ roots of the core. The
bound remains unchanged if a million complete blocks are appended.
This is why the estimate remains useful even when $m/n$ is very small.

\clearpage

\subsection{A bound on the entire coefficient sequence}\label{sec:major}

Use reciprocal powers of $y=x-3$. With $z=1/y$, define
\[
 G_F(z)=z^nR_F(3+1/z)=\prod_i(1-a_i z),
 \qquad M(z)=z^3 L(3+1/z)=1-9z^2-6z^3 .
\]
Set $G_*$ analogously and put
\[
 Q(z)=\frac{G_*(z)-G_F(z)}{\delta z^4}
      =\sum_{i=0}^{r} q_i z^i .
\]
In particular $R_*-R=\delta\sum_i q_i(x-3)^{r-i}$.
For power series write $P\preceq V$ when $|\coef i P|\le\coef i V$
for every $i$. The triangle inequality permits addition, multiplication
and exponentiation of such majorants.

\begin{lemma}\label{lem:major}
We have $q_0=1$, $q_1=4$, $q_2\ge-3n-5$ and $Q\preceq U_n$, where
\begin{equation}\label{eq:U}
 U_n(z)=\frac{1+4z+84z^2/(1-5z)}{(1-9z^2-6z^3)^2}
          \exp\!\left(\frac{3nz^2}{1-5z}\right).
\end{equation}
\end{lemma}
\begin{proof}
Let $\ell_F=\log G_F$ and put
$V_F(z)=\sum_i L(\lambda_i)^2/(1-a_i z)$.
All logarithms are expanded at zero, where the products equal one.
The change of variable in \eqref{eq:key} gives
\[
 \ell_F'-\frac n3\,\frac{M'}{M}
   =-\frac{4Dz^3(1+5z)+z^5 V_F}{M^2}.
\]
The term involving $n$ is common to both boards. Subtract in the
order that makes the leading term positive.
\begin{equation}\label{eq:logdiff}
 (\ell_*-\ell_F)'=
 \frac{4\delta z^3(1+5z)+z^5(V_F-V_*)}{M^2}.
\end{equation}
Since $|a_i|\le5$, Lemma~\ref{lem:res} gives
$V_F-V_*\preceq504\delta/(1-5z)$. In addition $1/M^2$ has nonnegative
coefficients. Integrate term by term and divide by $\delta z^4$.
The three groups starting at degrees $3,4,5$ in \eqref{eq:logdiff}
have integration divisors at least $4,5,6$, respectively. Thus
\begin{equation}\label{eq:theta}
 \Theta:=\frac{\ell_*-\ell_F}{\delta z^4}
 \preceq\frac{1+4z+84z^2/(1-5z)}{M^2}.
\end{equation}
This explains the $84$ in \eqref{eq:U}. Retaining the signs of the
first three terms also gives
\[
 \Theta=1+4z+\left(12+\frac{\nu_F-\nu_*}{6\delta}\right)z^2+O(z^3).
\]

\begin{plate}
\begin{tikzpicture}[x=1cm,y=.94cm]
 \node[note,anchor=east] at (3.28,0){before integration};
 \node[note,anchor=east] at (3.28,-2.13){after division by $z^4$};
 \foreach \x/\a/\b/\c in
   {5/{4z^3}/4/1,8.35/{20z^4}/5/{4z},12.2/{504z^5/(1-5z)}/6/{84z^2/(1-5z)}}{
    \node[text=Ocean] at (\x,0){$\a$};
    \draw[flow] (\x,-.33)--(\x,-1.76);
    \node[note,fill=white,inner sep=1pt] at (\x,-1.02){divisor $\ge \b$};
    \node[text=Pine] at (\x,-2.13){$\c$};}
\end{tikzpicture}
\captionof{figure}{From \eqref{eq:logdiff} to \eqref{eq:theta}, with
$\delta$ removed. Each entry stands for a coefficient bound including
the common factor $1/M^2$. Its nonnegative powers can only increase
the integration divisors.}
\end{plate}

\clearpage

\stephead{Returning from logarithms to products.}
The difference of two exponentials is the integral of the derivative
along the segment joining their exponents. Hence
\begin{equation}\label{eq:interpolate}
 Q=\Theta \int_0^1 \exp\big((1-t)\ell_F+t\ell_*\big)\df t .
\end{equation}
This is also a formal identity, since each coefficient in the integrand
is a polynomial in $t$. For each board the coefficient of $z$ in its
logarithm is zero. For $h\ge2$,
\[
 \big|\coef h\ell_F\big|
   =\left|\frac1h\sum_i a_i^h\right|
   \le\frac{5^{h-2}}h\sum_i a_i^2
   \le3n\,5^{h-2}.
\]
The same bound holds for $\ell_*$ and their convex combinations.
Consequently the integral in \eqref{eq:interpolate} is majorized by
$\exp(3nz^2/(1-5z))$, and it begins $1-3nz^2+O(z^3)$. Multiplication
by \eqref{eq:theta} proves \eqref{eq:U} and yields
\[
 q_2=12-3n+\frac{\nu_F-\nu_*}{6\delta}
 \ge 12-3n-\frac{696}{42}\ge-3n-5 .
\]
\end{proof}

\stephead{The finite version in Lean.}
One can also avoid integration in \eqref{eq:interpolate}. Write
$A=\ell_*$, $B=\ell_F$ and $C=3nz^2/(1-5z)$. For $d\ge1$,
\[
 A^d-B^d=(A-B)\sum_{h=0}^{d-1}A^h B^{d-1-h}.
\]
The sum on the right is majorized by $dC^{d-1}$. Dividing by $d!$
and summing gives the same exponential factor. Through degree $n$
only finitely many powers contribute, since $A$ and $B$ have zero
constant term. This is the argument of \lean{Major.trunc\_sub}.

\subsection{Summing the errors}

\begin{lemma}\label{lem:high}
If $m\ge12$ and $4\le j\le n-4$, then $f_j(R_F)<f_j(R_*)$.
\end{lemma}
\begin{proof}
Write $u_i=\coef i U_n\ge0$. The difference divided by $\delta$ is
\begin{equation}\label{eq:tail}
 \frac{f_j(R_*)-f_j(R_F)}{\delta}=
 A(r,j)+4A(r-1,j)+\sum_{i=2}^r q_i A(r-i,j).
\end{equation}

\stephead{Orders $n\ge51$.}
For $0\le b\le a$ the product $\fa ab$ of the $b$ largest integers
through $a$ is at least $(a/3)^b$. Indeed their geometric mean is at
least $(a!)^{1/a}\ge a/e$ for $a>0$, using $a^a/a!\le e^a$.
Thus for $2\le i\le r$, with $\rho=3/(r-2)$, we have
\[
 \fa ri\ge r(r-1)((r-2)/3)^{i-2}\ge9\rho^{-i}.
\]
The factor nine is obtained by leaving the first two factors intact.
By \eqref{eq:monotone} the absolute value of the last sum in
\eqref{eq:tail} is at most $A(r,j)U_n(\rho)/9$.

Here $\rho\le1/15$ and $3n\rho^2/(1-5\rho)=27n/((n-6)(n-21))\le51/50$.
The exponential is less than three since $e^{51/50}\le e/(1-1/50)<3$.
The rational factor in \eqref{eq:U} is at most $21/10$ by substitution
of $1/15$. Thus $U_n(\rho)<7$. The positive first term alone suffices.

\clearpage
\stephead{Orders $12\le n\le50$.}
The coarse estimate by a single value of $U_n$ loses precision at the
smaller orders. We can keep each $u_i$ separately and use the better
one-sided bound on $q_2$. Put
\[
 G_{nj}=A(r,j)+4A(r-1,j),\qquad
 E_{nj}=(3n+5)A(r-2,j)+\sum_{i=3}^{r-j}u_i A(r-i,j).
\]
Here $G_{nj}$ is strictly positive. By Lemma~\ref{lem:major} the
right side of \eqref{eq:tail} is at least $G_{nj}-E_{nj}$.
The upper endpoint $r-j$ is valid because $A(h,j)=0$ for $h<j$.

There are $\sum_{n=12}^{50}(n-7)=936$ pairs. The integer recurrence in
Section~\ref{sec:orders} proves $E_{nj}<G_{nj}$ for all of them.
For the sharper numerical comparison $20E_{nj}<19G_{nj}$ in
Figure~\ref{fig:errors}, \lean{placements.py} uses the exact formula
\[
 A(h,j)=\sum_{\ell=j}^h \binom h\ell(-3)^{h-\ell}\ell!\binom\ell j.
\]
Compute $1/M$ by the recurrence $b_i=9b_{i-2}+6b_{i-3}$ with $b_0=1$
and negative indices zero. For $C=3nz^2/(1-5z)$ use $e_0=1$ and
$i e_i=\sum_{h=1}^i h(\coef h C)e_{i-h}$ for $e_i=\coef i\exp C$.
Multiply the series in \eqref{eq:U} through degree $r$. The largest
ratio is $1\,870\,915/1\,983\,366$ at $(n,j)=(14,4)$.

\stephead{Why the sign of $q_2$ matters.}
At this closest comparison, $r=10$ and the gain is $142\,802\,352$.
The five loss terms for $i=2,\ldots,6$ are
\[
 25\,346\,160+35\,562\,240+35\,507\,160+20\,340\,000+17\,950\,320
 =134\,705\,880 .
\]
The margin is $8\,096\,472$. Replacing the one-sided bound $47$ by
$u_2=144$ would increase the loss by $97A(8,4)=52\,310\,160$ and
the estimate would no longer decide the sign.
\end{proof}

\begin{plate}
\begin{tikzpicture}[x=.335cm,y=3.67cm]
 \draw[axis] (12,0)--(51.8,0) node[right]{$n$};
 \draw[axis] (12,0)--(12,1.18) node[above]{$E_{nj}/G_{nj}$};
 \foreach \t in {0,0.5,1}{
  \draw[guide] (12,\t)--(50,\t);
  \node[micro,anchor=east] at (11.84,\t){$\t$};}
 \foreach \t in {12,15,20,25,30,35,40,45,50}
   \node[micro,below] at (\t,-.018){$\t$};
 \draw[Ink,dashed] (12,.95)--(50,.95);
 \node[micro,above] at (46,.953){$19/20$};
 \input{figures/errors}
 \draw[link] (22,1.108)--(17.2,1.108)--(14.24,.966);
 \node[note,anchor=west] at (22,1.108){largest ratio at $(14,4)$};
 \node[dot] at (31,.75){};
 \node[note,anchor=west] at (31.5,.75){$j=4$};
 \node[square] at (38,.75){};
 \node[note,anchor=west] at (38.5,.75){$j=5$};
 \fill[Slate!64] (45,.75) circle[radius=1.1pt];
 \node[note,anchor=west] at (45.5,.75){$j\ge6$};
\end{tikzpicture}
\captionof{figure}{The estimated loss as a fraction of the first two
terms in \eqref{eq:tail}. Grey points show the other indices. All
ratios lie below the dashed line. The plot displays the rational
checks and plays no role in deciding their signs.}
\label{fig:errors}
\end{plate}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:small} identifies the two types and excludes every other
small core. A large core lies strictly below the second type by
Lemma~\ref{lem:low} for $0\le j\le3$ and Lemma~\ref{lem:high} for
$4\le j\le n-4$. These ranges exhaust $k=n-j\ge4$. The remaining
counts coincide by Corollary~\ref{cor:four}.
\end{proof}

\clearpage

\section{What the simultaneous ranking implies}\label{sec:cor}

\subsection{An arbitrary common block}

The opening example concerned a very specific extension. The simultaneous
comparison gives a sharp test for an extension of any size, with no
regularity condition on the new part.

\begin{corollary}\label{cor:extension}
Fix a forbidden board $H$ of order $b$. Let $\ell$ be the maximum
number of nonattacking rooks on $\al H$. Vary $F$ over the cubic forbidden
boards of order $n\ge10$. If $b-\ell\le n-4$, the permanent of the
allowed complement of $F\oplus H$ has the same unique first and second
types of $F$ as in Theorem~\ref{thm:main}. If $b-\ell>n-4$, the value
is independent of $F$.
\end{corollary}
\begin{proof}
In a complete placement the two off-diagonal rectangles contain the same
number $j$ of rooks. Once the two diagonal placements are chosen,
the remaining rows and columns can be matched in $(j!)^2$ ways. Thus
\begin{equation}\label{eq:outside}
 \per(\overline{F\oplus H})=
 \sum_{j=0}^{\min(n,b)}
 (j!)^2\,r_{n-j}(\al F)\,r_{b-j}(\al H).
\end{equation}
The least $j$ with a positive external weight is $b-\ell$ if this lies
in the summation range. If it exceeds $n$ the sum is zero. For
$j\le n-4$ one positive weight suffices to keep every strict comparison.
For $j>n-4$ all types contribute equally.
\end{proof}

\begin{plate}
\begin{tikzpicture}[x=1.05cm,y=.9cm]
 \node[tag,anchor=east] at (2.5,0) {$j$};
 \foreach \k in {0,...,10}{\node[note] at (3.2+\k,0) {$\k$};}
 \fill[Ocean!9] (2.73,-.38) rectangle (9.68,-2.11);
 \fill[Mist] (9.73,-.38) rectangle (13.68,-2.11);
 \draw[Slate,dashed] (9.7,.28)--(9.7,-2.18);
 \foreach \j/\y in {6/-.83,7/-1.69}{
  \node[note,anchor=east] at (2.51,\y) {$H=J_{\j}$};
  \foreach \k in {0,...,10}{\node[micro] at (3.2+\k,\y) {$0$};}
  \fill[white] (2.88+\j,\y-.33) rectangle (3.52+\j,\y+.33);
  \node[draw=Ember,fill=Ember!8,circle,inner sep=1.65pt] at (3.2+\j,\y) {$+$};}
 \node[note,text=Ocean] at (6.2,-2.53) {strict ranking};
 \node[note] at (11.68,-2.53) {all equal};
\end{tikzpicture}
\captionof{figure}{External weights for $n=10$. A full forbidden block
$J_b$ forces $j=b$. At $b=6$ the four-rook count still sees the entire
ranking. At $b=7$ only the three-rook count remains.}
\end{plate}

For example, the first two four-rook counts on the ten-by-ten board
are $262\,039$ and $262\,034$. The first row of the figure therefore
gives a gap of $5\,(6!)^2=2\,592\,000$ after adjoining $J_6$.
Adjoining $J_7$ instead gives a gap of zero.

\subsection{One more row of a Latin rectangle}
For a three-row Latin rectangle on $n$ symbols, forbid in each column
the three symbols already used there. The next row is a perfect matching
of the allowed board. Conversely every cubic bipartite forbidden graph
decomposes into three perfect matchings. Indeed, regularity gives Hall's
condition by edge counting, and deleting a perfect matching preserves
regularity. Thus the two permanent values are also the two largest
distinct numbers of one-row extensions. Uniqueness concerns the incidence
pattern. Different decompositions into three rows may give the same pattern.

\clearpage

\subsection{Why two unique ranks are the most one can ask for}

For four and five rooks, one integer controls the entire ordering.
This makes it possible to locate the first failure of uniqueness
without searching through the list of cores.

\begin{proposition}\label{prop:third}
For every $n\ge12$ divisible by three, exactly four types tie for the
third largest distinct count, both for four and for five rooks. Their
cores are shown in Figure~\ref{fig:third}.
\end{proposition}

\begin{plate}
\begin{tikzpicture}[x=.377cm,y=.377cm]
 \begin{scope}\gridTwin
   \draw[Ember,line width=1pt] (-.38,0)--(-.61,0)--(-.61,-2)--(-.38,-2);
   \node[note] at (3,-7.3) {twin rows};
 \end{scope}
 \begin{scope}[shift={(9.6,0)}]\gridRepeat
   \draw[Ember,line width=1pt] (0,.38)--(0,.61)--(2,.61)--(2,.38);
   \node[note] at (3,-7.3) {twin columns};
 \end{scope}
 \begin{scope}[shift={(19.2,0)}]\gridCube
   \node[note] at (3,-7.3) {no twins};
 \end{scope}
 \begin{scope}[shift={(29.2,0)}]\gridRing
   \node[note] at (4.5,-10.3) {three near blocks};
 \end{scope}
 \draw[guide] (0,-8.65)--(25.2,-8.65);
 \node[note] at (12.6,-10.3) {order six, six four-cycles};
\end{tikzpicture}
\captionof{figure}{Four cores of deficit twelve. The first two are
transposes up to relabelling. Row and column permutations cannot
interchange them. On the right, three extra edges connect the near
blocks in a cycle. Append full blocks to reach the desired order.}
\label{fig:third}
\end{plate}

\begin{proof}
By Corollary~\ref{cor:four} the four-rook count decreases with $D$.
For five rooks, applying $T_{n-5}$ to \eqref{eq:leading} gives the same
ordering, with the differences multiplied by
$(n-4)^2+16-3n=n^2-11n+32>0$. The first two deficits are zero and eight.
Since $3\mid m$, Lemma~\ref{lem:loss} leaves only $m=6,9$ to check for
a further deficit at most twelve.

\stephead{Order six.}
A near block gives $S$. Otherwise, if there are twins, their three
columns receive their last ones from three different rows. The sixth
row occupies the other three columns. Each of the three intermediate
rows must use two of these last columns, missing a different one.
This forces the first drawing, which has six four-cycles.

Without twins let $d$ count disjoint row pairs. The other $15-d$ pairs
have overlap one or two. Their overlaps sum to $18$, so $c=3+d\le6$.
Equality requires three complementary pairs. Encode each column by the
three bits selecting one row in each pair. Each bit is balanced. Six
different columns must omit two opposite vertices of the binary cube,
giving the third drawing. If a column repeats, make both copies $000$
by interchanging rows. Each bit now needs just one more zero. Two of
these zeros in the same column would give twin rows. Thus the remaining
columns are $011,101,110,111$, giving the second drawing.

\stephead{Order nine.}
Here $D\ge12$. Equality in Lemma~\ref{lem:loss} requires three twin
pairs with disjoint supports and a $2+1$ split in each support. Each
of the three remaining rows must take one double share, since it
cannot take two. The single shares form a permutation with no fixed
point on three objects. This is a three-cycle, unique up to relabelling.
The last drawing realizes it and has fifteen four-cycles.
\end{proof}

\clearpage

\subsection{How far apart are the two values?}\label{sec:gaps}

Denote the two counts by $M_{n,k}>S_{n,k}$ and let
$\Delta_n=8,5,1$ according as $n\bmod3=0,1,2$. These are the differences
between the two four-cycle counts. At the least common block order $h$ in
each residue class, the three differences of rook polynomials are
\begin{equation}\label{eq:gap-poly}
 \begin{array}{c|cl}
 h & \text{difference} & \text{polynomial}\\\hline
 6 & L^2-R_S & 8x^2-16x+16\\
 7 & L R_A-R_T &5x^3-25x^2+42x-22\\
 5 & R_B-R_C & x+1
 \end{array}
\end{equation}
Multiplying by $L^{(n-h)/3}$ and applying $T_{n-k}$ gives the exact gap.

\begin{proposition}\label{prop:gap}
Uniformly for $4\le k\le n$, with $p=k/n$,
\begin{equation}\label{eq:ratio}
 \frac{M_{n,k}-S_{n,k}}{M_{n,k}}
 =\Delta_n\,\frac{\fa k4}{\fa n4^2}
 \left(1+\frac{12-8p}{n}+O(n^{-2})\right).
\end{equation}
In particular $n^4(M_{n,n}-S_{n,n})/M_{n,n}
=\Delta_n(1+10/n+O(n^{-2}))$.
\end{proposition}

\begin{plate}
\begin{tikzpicture}[x=.216cm,y=.219cm]
 \foreach \v in {0,5,10,15,20}{
 \draw[guide] (10,\v)--(68,\v);
 \node[micro,anchor=east] at (9.65,\v){$\v$};}
 \draw[axis] (10,0)--(71,0) node[right]{$n$};
 \draw[axis] (10,0)--(10,22.4);
 \foreach \v in {10,20,...,60,68}{\node[micro,below] at (\v,-.2){$\v$};}
 \foreach \v/\co in {8/Ocean,5/Ember,1/Pine}{
 \draw[\co,dashed,thin] (10,\v)--(68,\v);
 \node[micro,text=\co,anchor=west] at (68.5,\v){$\v$};}
 % Generated by figures.py from the accompanying data.
\draw[Ocean,line width=1.1pt] plot coordinates {(12.00000,20.653221) (15.00000,16.448940) (18.00000,14.515742) (21.00000,13.276963) (24.00000,12.425361) (27.00000,11.806547) (30.00000,11.337612) (33.00000,10.970477) (36.00000,10.675483) (39.00000,10.433404) (42.00000,10.231251) (45.00000,10.059944) (48.00000,9.912953) (51.00000,9.785463) (54.00000,9.673847) (57.00000,9.575323) (60.00000,9.487720) (63.00000,9.409323) (66.00000,9.338756)};
\node[dot] at (12.00000,20.653221) {};
\node[dot] at (15.00000,16.448940) {};
\node[dot] at (18.00000,14.515742) {};
\node[dot] at (21.00000,13.276963) {};
\node[dot] at (24.00000,12.425361) {};
\node[dot] at (27.00000,11.806547) {};
\node[dot] at (30.00000,11.337612) {};
\node[dot] at (33.00000,10.970477) {};
\node[dot] at (36.00000,10.675483) {};
\node[dot] at (39.00000,10.433404) {};
\node[dot] at (42.00000,10.231251) {};
\node[dot] at (45.00000,10.059944) {};
\node[dot] at (48.00000,9.912953) {};
\node[dot] at (51.00000,9.785463) {};
\node[dot] at (54.00000,9.673847) {};
\node[dot] at (57.00000,9.575323) {};
\node[dot] at (60.00000,9.487720) {};
\node[dot] at (63.00000,9.409323) {};
\node[dot] at (66.00000,9.338756) {};
\draw[Ember,line width=1.1pt] plot coordinates {(10.00000,14.168320) (13.00000,12.200165) (16.00000,10.085501) (19.00000,8.930163) (22.00000,8.195087) (25.00000,7.688720) (28.00000,7.319521) (31.00000,7.038758) (34.00000,6.818223) (37.00000,6.640502) (40.00000,6.494279) (43.00000,6.371891) (46.00000,6.267967) (49.00000,6.178633) (52.00000,6.101026) (55.00000,6.032983) (58.00000,5.972843) (61.00000,5.919307) (64.00000,5.871346) (67.00000,5.828133)};
\node[square] at (10.00000,14.168320) {};
\node[square] at (13.00000,12.200165) {};
\node[square] at (16.00000,10.085501) {};
\node[square] at (19.00000,8.930163) {};
\node[square] at (22.00000,8.195087) {};
\node[square] at (25.00000,7.688720) {};
\node[square] at (28.00000,7.319521) {};
\node[square] at (31.00000,7.038758) {};
\node[square] at (34.00000,6.818223) {};
\node[square] at (37.00000,6.640502) {};
\node[square] at (40.00000,6.494279) {};
\node[square] at (43.00000,6.371891) {};
\node[square] at (46.00000,6.267967) {};
\node[square] at (49.00000,6.178633) {};
\node[square] at (52.00000,6.101026) {};
\node[square] at (55.00000,6.032983) {};
\node[square] at (58.00000,5.972843) {};
\node[square] at (61.00000,5.919307) {};
\node[square] at (64.00000,5.871346) {};
\node[square] at (67.00000,5.828133) {};
\draw[Pine,line width=1.1pt] plot coordinates {(11.00000,2.910736) (14.00000,2.024118) (17.00000,1.805181) (20.00000,1.656534) (23.00000,1.552430) (26.00000,1.476024) (29.00000,1.417792) (32.00000,1.372041) (35.00000,1.335200) (38.00000,1.304922) (41.00000,1.279614) (44.00000,1.258154) (47.00000,1.239731) (50.00000,1.223748) (53.00000,1.209752) (56.00000,1.197396) (59.00000,1.186409) (62.00000,1.176575) (65.00000,1.167724) (68.00000,1.159715)};
\node[target] at (11.00000,2.910736) {};
\node[target] at (14.00000,2.024118) {};
\node[target] at (17.00000,1.805181) {};
\node[target] at (20.00000,1.656534) {};
\node[target] at (23.00000,1.552430) {};
\node[target] at (26.00000,1.476024) {};
\node[target] at (29.00000,1.417792) {};
\node[target] at (32.00000,1.372041) {};
\node[target] at (35.00000,1.335200) {};
\node[target] at (38.00000,1.304922) {};
\node[target] at (41.00000,1.279614) {};
\node[target] at (44.00000,1.258154) {};
\node[target] at (47.00000,1.239731) {};
\node[target] at (50.00000,1.223748) {};
\node[target] at (53.00000,1.209752) {};
\node[target] at (56.00000,1.197396) {};
\node[target] at (59.00000,1.186409) {};
\node[target] at (62.00000,1.176575) {};
\node[target] at (65.00000,1.167724) {};
\node[target] at (68.00000,1.159715) {};

 \node[dot] at (31,19.1){};
 \node[note,anchor=west] at (32,19.1){$3\mid n$};
 \node[square] at (42,19.1){};
 \node[note,anchor=west] at (43,19.1){$n\equiv1$};
 \node[target] at (55,19.1){};
 \node[note,anchor=west] at (56,19.1){$n\equiv2$};
 \node[micro,rotate=90] at (5.25,11.7){$n^4$ times the relative gap};
\end{tikzpicture}
\captionof{figure}{All 59 permanent gaps for $10\le n\le68$, grouped
modulo three. Dashed lines indicate the three limits. Only the plotted
ratios are converted to floating point. The counts in the accompanying
CSV file are integers.}
\label{fig:gaps}
\end{plate}

For instance, at order 68 the relative permanent gap is approximately
$5.42\cdot10^{-8}$. A computation with relative error $10^{-6}$ would
not separate the two answers. For four rooks the corresponding gap is
one placement in $13\,289\,704\,493\,966$.

The plot shows why relative error alone is a poor way to detect the
second type at large orders. The proof of Proposition~\ref{prop:gap}
will keep the small factor $\fa k4/\fa n4^2$ outside the error term,
including when $k$ stays fixed.

\clearpage
\begin{proof}[Proof of Proposition~\ref{prop:gap}]
For fixed $a\ge0$, put $N=3q+a$, $0\le j\le N$, $K'=N-j$ and
$p=K'/N$ temporarily. We first show, uniformly in $j$, that
\begin{equation}\label{eq:avoid}
 \frac{T_j(x^a L^q)}{T_j(x^N)}
 =e^{-3p}\left(1+\frac{3ap+B(p)}N+O_a(N^{-2})\right),
 \qquad B(p)=-\tfrac32 p(3-p).
\end{equation}
The $a$ extra rows and columns have no forbidden squares. Write $r_i$
for the number of $i$-matchings of the $q$ full forbidden blocks, and
put $b_i=\binom i2$. The left side is the sum, for $0\le i\le N$, of
\begin{equation}\label{eq:pairing}
 \frac{(-3)^i}{i!}\,u_i\,v_i,\qquad
 u_i=\frac{i!\,r_i}{3^i\fa Ni},\qquad
 v_i=\frac{\fa{K'}i}{\fa Ni}.
\end{equation}
Indeed $T_j(x^{N-i})/T_j(x^N)=\fa{K'}i/\fa Ni^2$.

\stephead{Forbidden choices.}
Draw $i$ distinct rows in order and choose one of three slots
independently in each. An extra row fails, and two nonextra rows fail
as a pair if they choose the same column. Then $u_i$ is the probability
of no failure. Each successful ordered list gives a distinct ordering
of a forbidden matching, accounting for the factor $i!$. A single-row failure has probability $a/N$, a specified
pair failure $2(N-a)/(3N(N-1))$. Two distinct failure events intersect
with probability $O_a(N^{-2})$. For two pairs sharing a row, both other
rows must be in the block of that row. For disjoint events, after revealing one event only a bounded number
of possible partners for the next row can cause the second. More
explicitly, for a specified pair to fail, the first row must be among
the $N-a$ ordinary rows, the second one of the other two in its block,
and the second slot must agree with the first. After exposing any two
other rows, at most two partners remain among $N-3$. Since there are
$O((i+1)^4)$ pairs of failure events, the first two Bonferroni bounds give
\[
 u_i=1-\frac{ai+(2/3)b_i}{N}+O_a((i+1)^4/N^2).
\]

\stephead{Sampling without replacement.}
For $i$ independent uniform draws from $N$ objects, let $D$ be the
event of no repeat and $E$ the event that all objects are in a designated
set of size $K'$. Then $v_i=\Pr(E\mid D)$. Pair collisions give
\[
 \Pr(D)=1-b_i/N+O((i+1)^4/N^2),\qquad
 \Pr(E\cap D)=p^i-b_i p^{i-1}/N+O((i+1)^4/N^2)
\]
for $i\ge1$. Indeed each specified collision in $E$ costs
$p^{i-1}/N$, and any two distinct collisions have probability $N^{-2}$.
Since $|v_i-p^i|\le\Pr(D^c)\le b_i/N$, substitution in
$v_i\Pr(D)=\Pr(E\cap D)$ gives
\[
 v_i=p^i-b_i(1-p)p^{i-1}/N+O((i+1)^4/N^2).
\]
This argument avoids division by a small estimate for $\Pr(D)$.
In detail, $v_i=p^i+b_i(v_i-p^{i-1})/N+O((i+1)^4/N^2)$, and the
replacement of $v_i$ by $p^i$ inside the correction costs at most
$b_i^2/N^2$. No lower bound on $p$ is needed.

\clearpage

\stephead{Summing and taking the ratio.}
Insert both estimates in \eqref{eq:pairing}, with $u_0=v_0=1$.
The errors are summable against $3^i/i!$, uniformly in $p$.
Extending the main sums beyond $N$ costs $O_a(N^{-2})$ by the
factorial tail. Using the exponential series and its first two
derivatives, the coefficient of $e^{-3p}/N$ is
\[
 3ap-3p^2-\tfrac92p(1-p)=3ap+B(p).
\]
This proves \eqref{eq:avoid}.

For a fixed monic factor $x^a+c x^{a-1}+\cdots$ in place of $x^a$,
replace $3ap$ in \eqref{eq:avoid} by $(3a+c)p$. To see this,
$T_j(x^{N-1})/T_j(x^N)=p/N$. Apply \eqref{eq:avoid} at $N-1$
to the second term, whose density changes by $O(1/N)$.
All further terms contribute $O_a(N^{-2})$ for our fixed polynomials.
Terms of degree below $j$ vanish, so the conclusion includes $K'=0$.

Return to $p=k/n$, $j=n-k$. For the first type the leading correction
$c=-3a$ cancels $3a$. For the difference in \eqref{eq:gap-poly} divide
by $\Delta_n$ and use $a=h-4$, $c=16-3h$. Then $3a+c=4$.
Writing $p'=(k-4)/(n-4)$ we obtain
\begin{align*}
 M_{n,k}
  &=T_j(x^n)e^{-3p}\big(1+B(p)/n+O(n^{-2})\big),\\
 M_{n,k}-S_{n,k}
  &=\Delta_n T_j(x^{n-4}) e^{-3p'}
    \left(1+\frac{4p'+B(p')}{n-4}+O(n^{-2})\right).
\end{align*}
The ratio of the two $T_j$ factors is $\fa k4/\fa n4^2$.
Since $p-p'=4(1-p)/(n-4)$, the exponentials contribute
$12(1-p)/n$ at first order and the parentheses contribute $4p/n$.
Their sum is the stated correction. For $k=n$, expanding
$n^4/\fa n4=1+6/n+O(n^{-2})$ gives the last assertion.
\end{proof}

\stephead{Reading the error term.}
At order $68$ we have $\Delta_n=1$. Write $g_0=\fa k4/\fa{68}4^2$
and $g_1=g_0(1+(12-8k/68)/68)$. The last column is the ratio of
two exact integers computed by \lean{tables.py}, rounded here.
\begin{center}
\begin{tabular}{rccc}
\toprule
$k$ & Leading term $g_0$ & With correction $g_1$ & Actual relative gap\\
\midrule
4  & $6.28245\cdot10^{-14}$ & $7.34764\cdot10^{-14}$ & $7.52462\cdot10^{-14}$\\
34 & $2.91355\cdot10^{-9}$  & $3.25632\cdot10^{-9}$  & $3.29559\cdot10^{-9}$\\
68 & $5.11634\cdot10^{-8}$  & $5.41730\cdot10^{-8}$  & $5.42395\cdot10^{-8}$\\
\bottomrule
\end{tabular}
\end{center}
For fixed $k$ the gap as a fraction of the larger count is of order
$n^{-8}$. When $k/n$ tends to a positive limit it is of order $n^{-4}$.
The relative error in \eqref{eq:ratio} stays of order at most $n^{-2}$
across the whole transition.

\subsection{Scope of the result}

Even at order ten the ranking of two other boards can reverse.
With four rooks $S\oplus A$ beats $B\oplus B$ by $262\,031-262\,027=4$.
With ten rooks $B\oplus B$ wins by $126\,792-126\,772=20$.
Both calculations use the polynomials in Section~\ref{sec:rook}.
Proposition~\ref{prop:third} also shows why uniqueness stops at two.
The classification for general line sums remains open.

The main conclusion is that once $n\ge10$, every allowed count that can
distinguish the boards chooses the same first and second patterns.
A common external block can erase this distinction exactly when it forces
the original board to use at most three of its own squares.

\clearpage
\section{How Lean checks the ranking}\label{sec:verify}

The main declarations in \lean{Minc/Main.lean} start from forbidden
boards or from binary matrices. In particular, the permanent theorem
uses Mathlib's \lean{Matrix.permanent}. The column and row sums are
part of the statement.

\leanlabel{The class of matrices and its equivalence relation}
\begin{Verbatim}
structure Regular (X : Matrix (Fin n) (Fin n) ℕ) : Prop where
  binary : ∀ i j, X i j = 0 ∨ X i j = 1
  row : ∀ i, ∑ j, X i j = n-3
  col : ∀ j, ∑ i, X i j = n-3

def SameType (X Y : Matrix (Fin n) (Fin n) ℕ) : Prop :=
  ∃ a b : Equiv.Perm (Fin n), ∀ i j, X i j = Y (a i) (b j)
\end{Verbatim}

\leanlabel{The two explicit extremizers}
\begin{Verbatim}
theorem permanents (b : Base) (q : ℕ) :
    TwoBest Regular SameType Matrix.permanent
      (allowMat (winner b q)) (allowMat (runnerUp b q)) := by
\end{Verbatim}
Here \lean{b} selects the starting order $10$, $11$ or $12$.
The order is \lean{b.order}$+3q$. The function \lean{allowMat} puts
a zero in each forbidden position and a one everywhere else.

Write $s$ for the score and $\sim$ for the stipulated equivalence.
The predicate \lean{TwoBest} says that $W,S$ are admissible,
$s(W)>s(S)$, and every admissible $X$ satisfies
\[
\begin{aligned}
 s(X)=s(W)&\ \Longleftrightarrow\ X\sim W,\\
 s(X)=s(S)&\ \Longleftrightarrow\ X\sim S,\\
 X\not\sim W,\ X\not\sim S &\ \Longrightarrow\ s(X)<s(S).
\end{aligned}
\]
This records uniqueness and excludes a value strictly between the two.
The theorem \lean{all\_placements} on page~\pageref{thm:main} uses the
same predicate with $s(F)=r_k(\al F)$.

\stephead{From boards to polynomials.}
In \lean{BoardDefs} a placement is a finite set of cells on which each
of the two coordinate projections is injective. The module \lean{Count}
proves inclusion--exclusion and identifies full placements with
permutations. The equality in \lean{count\_eq} fixes the scaling.
\begin{Verbatim}
theorem count_eq (j : ℕ) (hj : j ≤ n) :
    Minc.Extend.f (rook R) j = (j.factorial:ℤ) * (count R (n-j):ℤ) := by
\end{Verbatim}
The module \lean{Decompose} extracts complete components by moving
three identical rows and their common support to the end. The theorem
\lean{rook\_join} then multiplies the polynomials, and
\lean{count\_attach\_full} counts both new strips for a full forbidden
block of any order.

\clearpage

\subsection{Which prefixes can survive?}\label{sec:prefix}

For core orders four through ten the formal proof uses a different
completeness argument from the orbit sums in Section~\ref{sec:finite}.
Read each row as a binary integer, with the most significant bit on the
left. Of all row and column labellings take one whose sequence of rows is
lexicographically greatest. It exists because the orbit is finite.
The first $d$ rows form its \emph{prefix} of length $d$.

\stephead{An improvement at the first differing bit decides the case.}
Permute the first $d$ rows among themselves and the columns in any way.
If the new prefix is greater, every completion of the old prefix fails
the maximality test. The column permutation also acts on rows yet to
be written. This is harmless because the strict comparison is already
decided above them.

\begin{plate}
\begin{tikzpicture}[x=.64cm,y=.61cm]
 \foreach \s/\u/\v/\w/\heading in
  {0/28/26/19/{Candidate},8.3/26/28/19/{Swap rows 1, 2},
   16.6/28/26/21/{Swap columns 3, 4}}{
  \begin{scope}[shift={(\s,0)}]
   \node[tag] at (2.5,.98) {\heading};
   \foreach \i in {1,2,3,4,5}
       \node[micro] at (\i-.5,.35) {\i};
   \fill[Mist] (0,-3) rectangle (5,-5);
   \foreach \r/\f in {0/\u,1/\v,2/\w}{
    \foreach \j in {0,1,2,3,4}{
      \pgfmathtruncatemacro{\occupied}{mod(floor(\f/(2^(4-\j))),2)}
      \ifnum\occupied=1
        \fill[Ocean] (\j,-\r) rectangle ++(1,-1);
      \fi}
    \node[note,anchor=west] at (5.05,-\r-.5) {$\f$};}
   \draw[step=1,Slate!38,very thin] (0,0) grid (5,-5);
   \draw[Slate] (0,0) rectangle (5,-5);
   \draw[Slate,thick] (0,-3)--(5,-3);
   \node[note,fill=Mist,inner sep=2pt] at (2.5,-4) {any completion};
  \end{scope}}
 \draw[flow] (6.2,-1.4)--(7.85,-1.4);
 \draw[flow] (14.5,-1.4)--(16.15,-1.4);
 \draw[Ember,very thick] (2.05,-2.05) rectangle (2.95,-2.95);
 \draw[white,very thick] (19.1,-2.5) circle[radius=.27];
 \draw[Ember,thick] (18.63,-2.03) rectangle (19.57,-2.97);
\end{tikzpicture}
\captionof{figure}{A prefix from the order-five certificate.
The two swaps restore the first two rows and change the third from
$10011_2=19$ to $10101_2=21$. The framed bit rises from zero to one.
Even the most favourable last two rows cannot reverse this comparison.}
\label{fig:swap}
\end{plate}

\stephead{Covering every possible next row.}
Rows decrease weakly and no row occurs three times. Columns already
full are unavailable. A column needing one entry in every remaining
row must occur now. If adjacent columns have identical histories, a
new $01$ in them is impossible, since swapping the two columns gives
a larger prefix. These tests leave a set of possible triples.
The checker recomputes that set and demands a branch for every member.
A branch must supply either an improving permutation, a further
verified subtree, or a terminal comparison. An omitted necessary branch
prevents the proof from closing.

\stephead{Checking a terminal comparison.}
Store the unsigned weight of each occupied column set $U$ in one digit
of an integer. Each row has three forbidden squares, so the total weight
after $d$ rows is at most $4^d$. Digits of $2m+2$ bits therefore suffice.
To add a rook in column $i$, retain only digits whose sets omit $i$
and shift them by $2^i$ digit positions, numbering bits from zero on
the right. The proof of \lean{RookDP.rook\_eq} identifies the resulting
coefficients, with their signs restored, with \eqref{eq:rook}.
Lean checks the exceptional types and the strict inequalities over all
$1\,439$ surviving complete boards.

\clearpage

\subsection{Why six point evaluations suffice at order eleven}\label{sec:six}

The last row of the census in Section~\ref{sec:finite} accounts for
$7\,403$ of the $8\,842$ types. The formal proof avoids enumerating
that row. The reason is that the first five moments already determine
half of the twelve coefficients of $R_F$.

\stephead{Separate the six unknown coefficients.}
Let $F$ be a core of order eleven. Lemma~\ref{lem:loss} gives
$15\le D\le33$. Put $y=x-3$. Newton's identities applied to
\eqref{eq:mom} give
\[
\begin{aligned}
 R_F(x)&=H_D(y)+P(y),\qquad \deg P\le5,\\
 H_D(y)&=y^{11}-33y^9-22y^8+(396-D)y^7+(528-4D)y^6 .
\end{aligned}
\]
Thus six samples determine the entire unknown part. We only need
upper and lower bounds on those samples.

\stephead{Bound each sample.}
Use the following nodes $x_i$ and let $U_i(D)$ interpolate linearly
between the two entries in its column.
\begin{center}
\begin{tabular}{crrrrrr}
\toprule
$8x_i$ & 2 & 6 & 19 & 21 & 50 & 63\\\midrule
$U_i(15)$ &495&485&1\,400&1\,990&38\,700&4\,400\,000\\
$U_i(33)$ &450&800&2\,400&2\,450&158\,000&3\,720\,000\\
\bottomrule
\end{tabular}
\end{center}
Then $|R_F(x_i)|\le U_i(D)$. To prove this, use the Bernstein test of
Section~\ref{sec:interval} with $t(y)=|y-x_i|$. The proof of that
test works for any $w>0$ and any lower bound on the minimum defining
$q$. The file \lean{PointData.lean} gives the polynomials,
subdivisions and witnesses $w,q$. Summing over the roots bounds the product by the
exponential of an affine function of $D$. The two endpoint estimates
and convexity give the displayed bounds on the whole interval.

\stephead{Apply the functional before estimating.}
Write $z_i=x_i-3$ and let $\ell_i(y)=\prod_{h\ne i}(y-z_h)/(z_i-z_h)$.
Since $P(y)=\sum_i P(z_i)\ell_i(y)$, put $w_{ji}=f_j(\ell_i(x-3))$,
extending $f_j$ by linearity to rational coefficients. Then
\[
 f_j(R_F)\le f_j(H_D(x-3))
       +\sum_i \bigl(|w_{ji}|U_i(D)-w_{ji}H_D(z_i)\bigr).
\]
The right side is affine in $D$. Subtract it from $f_j(R_C L^2)$
at both endpoints. The integer parts of the resulting lower bounds
on the gap are as follows.
\begin{center}\small
\begin{tabular}{crrrrrrrr}
\toprule
$j$&0&1&2&3&4&5&6&7\\\midrule
15&159&1\,973&19\,913&69\,766&143\,353&175\,140&115\,200&25\,200\\
33&3\,804&45\,130&212\,195&559\,880&925\,971&939\,831&529\,920&115\,920\\
\bottomrule
\end{tabular}
\end{center}
The row labels are the values of $D$. At $j=6,7$ the unknown part
vanishes from the comparison. All eight gaps are strictly positive.
The file \lean{eleven.py} displays the rational calculation.
In \lean{Eleven.lean}, linear arithmetic eliminates the six unknown
coefficients directly from the sample inequalities.

\clearpage

\subsection{From the root data to all remaining orders}\label{sec:orders}

\stephead{Which spectral facts enter the proof?}
The root lists in the integral and series comparisons come from
\lean{Board.spectrum}. The proof starts with matching deletion on
arbitrary vertex subsets, bounds the zeros by the same recursion and
computes the five power sums from its logarithmic derivative. In
particular, each occurrence of $D$ is tied to the board whose roots
are being used. The theorem \lean{Board.spectrum\_base} supplies the
three second-type factors. For $j\le3$, the module \lean{EnvData}
checks the 64 polynomial bounds on $[0,8]$, the growth bound and both
sums in Section~\ref{sec:interval}.

\stephead{One recurrence for all $j\ge4$.}
For the $936$ comparisons $E_{nj}<G_{nj}$ in
Section~\ref{sec:high} we need one integer calculation at each of
the 39 orders. To see how $j$ disappears, write $A_h=A(h,j)$. For
$h\ge5$ the recurrence of Lemma~\ref{lem:power} gives
\[
  (h-4)A_h\ \ge\ (h-j)A_h
          =h\bigl((h-3)A_{h-1}+3(h-1)A_{h-2}\bigr).
\]
All terms $A_h$ are nonnegative, and $A_h=0$ for $h<4$.
Begin with $99A_r+400A_{r-1}$, slightly less than $100G_{nj}$.
When the two current coefficients are $p,q$ at $h,h-1$,
subtract $100t$ from $p$, where $t$ bounds the loss coefficient at $h$.
Check $p\ge100t$, put $d=\lfloor(p-100t)/(h-4)\rfloor$, and pass to
\[
   \bigl(q+h(h-3)d,\quad 3h(h-1)d\bigr)
       \qquad\text{at degrees }h-1,\ h-2 .
\]
The inequality proves that this replacement can only decrease the
remaining lower bound. At $h=4$ only the subtraction is needed.

Here is the exact rule for $t$. Write $H_i$ for the coefficients of the
rational factor of \eqref{eq:U} and $C=3nz^2/(1-5z)$. Then
$\exp C\preceq1+C(1+\exp C)/2$, since
$1/i!\le1/(2(i-1)!)$ for $i\ge2$. Multiplying by the rational factor
gives upper bounds $V_i\ge u_i$ by induction, with negative indices zero,
\[
  V_i=H_i+\lceil 3nW_{i-2}/2\rceil,\qquad
  W_i=5W_{i-1}+H_i+V_i.
\]
Indeed, $W$ accumulates the coefficients of $(H+V)/(1-5z)$.
For $i=r-h$, use $t=0$ at $i=0,1$, $t=3n+5$ at $i=2$ and $t=V_i$
thereafter. The module \lean{Orders} checks the recurrence and proves
$100E_{nj}\le99A_r+400A_{r-1}<100G_{nj}$.

\stephead{Reproducing the proofs.}
The source directory \lean{anc/lean} pins Lean~4.37.1 and Mathlib.
With the dependencies available, the following commands build the
project and report the axioms of the results.
\begin{Verbatim}
lake build
lake env lean Audit.lean
\end{Verbatim}
For an offline build see \lean{anc/guide.json}. The audit reports only
\lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}.
The proofs cover the ranking, the extension and Latin rectangle
statements, the four third types and the uniform expansion.
They require no assumption about a search program.
For the separate orbit totals, interval margins, ratios and tables,
run \lean{census.py}, \lean{intervals.py}, \lean{placements.py}
and \lean{tables.py} under Python~3.10 or later in \lean{anc/checks}.
The 59 pairs of permanent values are also proved in \lean{ValuesCSV}.

\clearpage
\begingroup
\renewcommand{\refname}{References}

\endgroup


\begin{thebibliography}{99}
\setlength{\itemsep}{6pt}
\bibitem{ACH}
M.~Ab\'ert, P.~Csikv\'ari and T.~Hubai.
Matching measure, Benjamini--Schramm convergence and the monomer--dimer
free energy. \emph{Journal of Statistical Physics} \textbf{161} (2015), 16--34.
\doi{10.1007/s10955-015-1309-7}.
\src{https://arxiv.org/abs/1405.6740}{arXiv:1405.6740}.

\bibitem{CW}
G.-S.~Cheon and I.~M.~Wanless.
An update on Minc's survey of open problems involving permanents.
\emph{Linear Algebra and its Applications} \textbf{403} (2005), 314--342.
\doi{10.1016/j.laa.2005.02.030}.

\bibitem{DJP}
E.~Davies, M.~Jenssen and W.~Perkins.
A proof of the upper matching conjecture for large graphs.
\emph{Journal of Combinatorial Theory, Series B} \textbf{151} (2021), 393--414.
\doi{10.1016/j.jctb.2021.07.005}.
\src{https://arxiv.org/abs/2004.06695}{arXiv:2004.06695}.

\bibitem{FKM}
S.~Friedland, E.~Krop and K.~Markstr\"om.
On the number of matchings in regular graphs.
\emph{Electronic Journal of Combinatorics} \textbf{15} (2008), R110.
\doi{10.37236/834}.
\src{https://homepages.math.uic.edu/~friedlan/enmat12.1.08.pdf}{Author's copy}.

\bibitem{Godsil}
C.~D.~Godsil. Matchings and walks in graphs.
\emph{Journal of Graph Theory} \textbf{5} (1981), 285--297.
\doi{10.1002/jgt.3190050310}.

\bibitem{KR}
I.~Kaplansky and J.~Riordan. The problem of the rooks and its applications.
\emph{Duke Mathematical Journal} \textbf{13} (1946), 259--268.
\doi{10.1215/S0012-7094-46-01324-5}.

\bibitem{Lavi}
Y.~Lavi. \src{https://yair-lavi.com/mincs-list/problem-4/}{Maximum permanent
when $k\nmid n$}. \emph{Minc's list}, Problem~4.
Online catalogue, consulted 1 January 2027.

\bibitem{MM}
S.~Mani and P.~Mittal.
The upper matching conjecture for all but finitely many regular graphs.
Preprint, \src{https://hexagonmath.org/pdf/2612.04716v1}{Hexagon 2612.04716v1}
(2026).

\bibitem{MW}
B.~D.~McKay and I.~M.~Wanless.
Maximising the permanent of $(0,1)$-matrices and the number of extensions
of Latin rectangles. \emph{Electronic Journal of Combinatorics}
\textbf{5} (1998), R11.
\doi{10.37236/1349}.

\bibitem{Minc}
H.~Minc. \emph{Permanents}. Encyclopedia of Mathematics and its Applications,
vol.~6, Addison-Wesley, 1978.

\bibitem{Sheng}
M.~Sheng. Maximum one-row extensions of Latin rectangles.
The two-exception conjecture of McKay and Wanless.
Preprint, \src{https://hexagonmath.org/pdf/2612.04794v1}{Hexagon 2612.04794v1}
(20 December 2026).

\bibitem{Wanless}
I.~M.~Wanless.
Maximising the permanent and complementary permanent of $(0,1)$-matrices
with constant line sum. \emph{Discrete Mathematics} \textbf{205} (1999),
191--205. \doi{10.1016/S0012-365X(99)00048-5}.
\src{https://users.monash.edu.au/~iwanless/papers/complementDM.pdf}{Author's copy}.

\bibitem{Walks}
I.~M.~Wanless.
Counting matchings and tree-like walks in regular graphs.
\emph{Combinatorics, Probability and Computing} \textbf{19} (2010),
463--480. \doi{10.1017/S0963548309990678}.
\end{thebibliography}
\end{document}